\documentclass[11pt]{article}

\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!35!black,
  urlcolor=blue!60!black,
  pdftitle={Cyclotomic Weight Chambers for Reverse-Complement-Invariant Minimum Decycling Sets},
  pdfauthor={Oleksiy Babanskyy},
  pdfsubject={Cyclotomic weight chambers for reverse-complement-invariant minimum decycling sets},
  pdfkeywords={de Bruijn graph, minimum decycling set, reverse complement, cyclotomic field, DNA}
}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}

\newcommand{\A}{\mathcal A}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\RC}{\operatorname{RC}}
\newcommand{\rot}{\operatorname{rot}}
\newcommand{\tail}{\operatorname{tail}}
\newcommand{\head}{\operatorname{head}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\zetaK}{\zeta_k}
\newcommand{\PhiK}{\Phi_k}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\role}[1]{%
  \ifmmode\text{\normalfont #1}\else{\normalfont #1}\fi}

\setlist[itemize]{leftmargin=*,topsep=3pt,itemsep=2pt}
\setlist[enumerate]{leftmargin=*,topsep=3pt,itemsep=2pt}
\allowdisplaybreaks

\newcommand{\E}{\mathcal E}
\newcommand{\Rat}{\operatorname{Rat}}

\newcommand{\norm}[1]{\lVert#1\rVert_1}
\newcommand{\CF}{\mathcal C_F}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\pathfile}[1]{\texttt{\detokenize{#1}}}
\title{Cyclotomic Weight Chambers for\\
Reverse-Complement-Invariant Minimum Decycling Sets}
\author{Oleksiy Babanskyy}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For DNA order eight, the fixed labelled weights $(s(A),s(C),s(G),s(T))=(-\rho,-1,1,\rho)$ in $\mathcal W$, $\rho>1$, with fixed $A<C<G<T$ ties meet 21 ordinary complete-move components. Their entire union has optimum residual path length 141, including non-RC endpoints. A certified reverse-complement-invariant minimum decycling set of 8230 words instead attains 107 and is optimal in a different component. The atlas classifies $\mathcal W$, not all labelled antisymmetric weight maps. Certified 8232-word RC feedback sets attain length 105; the global cardinality problem remains $8230\le\tau_{\RC}(106)\le8232$.

A two-family selector determines equality strata, and an exact atlas has 86 walls, 173 strata and 114 terminals. Boolean classical retiming optimizes entire components; prescribed RC mate sums give two paired-move sectors, each costing at most one additional path unit. Beyond a component, conditional stable completion is exactly 2-SAT; bounded coordinates and antisymmetric heights describe endpoint and cardinality problems. Balanced closed-walk loads have an exact signed-real finite-pool closure. A certified exterior passes one such relaxation but requires at least 8235 selections in its stated real-gradient class at bound 106, without a global lower-bound claim.

Classical cyclotomic tensor relations and bounded signed-one-hot realization also give an all-order Farey spectrum of rational DNA embedding resonances. A real algebraic ratio is positionally realizable at some even order exactly when it belongs to a cyclotomic field. Complete arithmetic proofs and finite local exclusions are retained in the technical supplement.
\end{abstract}

\newcommand{\EvidenceDigest}{1c9666c6fa78651514c260d1da8569be4c530469e32b94241dfbcd474efdd034}

\section{Problem and main results}
\label{sec:introduction}
Minimum decycling sets (MDS) remove all directed cycles from a de Bruijn graph at minimum cardinality. They support sequence sketching; the ordinary minimum follows from Mykkeltveit's construction and the unavoidable-set formulation of Champarnaud, Hansel and Perrin \cite{Mykkeltveit1972,ChamparnaudHanselPerrin2004}. Recent work studies residual paths, move components and reverse-complement-aware sketches \cite{ZhengKingsfordMarcais2021,PellowEtAl2023,MarcaisDeBlasioKingsford2024,MarcaisElderKingsford2024}.

The imported parity construction \cite{Babanskyy2026Parity} admits arbitrary injective, nonzero, antisymmetric real weights. Our complete DNA atlas and its 141 bound concern precisely the fixed labelled family
\[
 \mathcal W=\{(s(A),s(C),s(G),s(T))=(-\rho,-1,1,\rho):\rho>1\},
\]
with the fixed lexicographic tie order $A<C<G<T$. The general labelled weight domain is larger and is not classified here. Length $L$ counts residual arcs in the lower graph $B(q,k-1)$; \Cref{sec:base} specifies the equivalent upper-graph and avoiding-word conventions.

\begin{theorem}[Fixed-family separation at DNA order eight]
\label{thm:headline-separation}
With these labels and ties, the terminals of $\mathcal W$ meet exactly 21 ordinary complete-move components. The minimum of $L$ over the union of these entire components is 141, including non-RC endpoints. A reverse-complement-invariant MDS with 8230 words instead has $L=107$, lies in a different component, and attains that component's optimum. There are also RC feedback sets with 8232 words and $L=105$. If $\tau_{\RC}(106)$ is the minimum cardinality of an RC feedback set at residual path bound 106, then
\[
 8230\le\tau_{\RC}(106)\le8232.
\]
Neither the global minimum length of an RC MDS nor the exact value of $\tau_{\RC}(106)$ is determined.
\end{theorem}
\begin{proof}
The atlas and component coverage are \Cref{prop:family-components}; the complete-component optima are \Cref{prop:component-optima}. The 107 witness and its component certificate are \Cref{thm:construction-107}. The cardinality statements and their evidence are developed in \Cref{prop:8232}. Since 107 is below 141, its component is outside the union.
\end{proof}

\begin{center}
\begin{tabular}{lll}
\toprule Domain & Cardinality & Certified residual length\\
\midrule Union of 21 components from $\mathcal W$ & 8230 & optimum 141\\
Separate RC MDS component & 8230 & optimum 107\\
RC feedback sets & 8232 & attaining 105\\
Global RC problem at bound 106 & $8230$--$8232$ & exact cost open\\
\bottomrule
\end{tabular}
\end{center}
Thus varying $\rho$ in $\mathcal W$ and then applying complete moves and inverses cannot reach the 107 witness. This does not exclude all other antisymmetric weight assignments.

\paragraph{Why the labels matter.}
At $k=4$, keep the same ties and compare $s_0=(-2,-1,1,2)$ with $s_1=(-2,1,-1,2)$. On the simple directed cycle
\[
\texttt{AAAC}\to\texttt{AACA}\to\texttt{ACAG}\to\texttt{CAGA}\to\texttt{AGAA}\to\texttt{GAAA}\to\texttt{AAAC},
\]
the first terminal selects only \texttt{AGAA}; the second selects \texttt{ACAG} and \texttt{AGAA}. Cycle sums of a gradient telescope, so these terminals belong to different ordinary complete-move components. A weight relabelling cannot silently be absorbed into $\mathcal W$ while the ties stay fixed.

\paragraph{Contribution and mathematical dependencies.}
The chain is weights, selector, chambers, components, escape from the fixed-family union, and limits of exterior relaxations. The two-family selector includes equality strata. Cycle-signature component invariance is due to Mar\c cais, DeBlasio and Kingsford \cite{MarcaisDeBlasioKingsford2024}; our component optimization specializes classical retiming \cite{LeisersonSaxe1991}. The two RC sectors use the tight-edge SCC criterion for UTVPI systems \cite{LahiriMusuvathi2005}, with Boolean endpoint reconstruction and legal paired moves. Stable completion specializes classical 2-SAT \cite{AspvallPlassTarjan1979}. Finite-pool closure specializes classical LP duality \cite{BoydVandenberghe2004} and yields signed real lifts, rather than Boolean endpoints. Polynomial complexity concerns the explicitly represented graph, whose size is exponential in word order.

The arithmetic results use classical cyclotomic tensor relations \cite{MartinReiner2005,DeCarliLaporta2026} and bounded signed-one-hot realization to obtain an all-order rational Farey spectrum and eventual algebraic realization. These are positional embedding statements: raw equalities need not be active selector walls. We use exact algebraic sign evaluation \cite{EmirisTsigaridas2005} and realizable sign arrangements \cite{BjornerEtAl1999}. General root-of-unity relations provide context \cite{Mann1965,ConwayJones1976,LamLeung2000,Steinberger2008,KoleyArikatla2019,ChristieDykemaKlep2020,KissEtAl2026}; these targeted comparisons do not certify exhaustive novelty.

\paragraph{Reading path.}
Section 2 fixes the construction and chambers; Section 3 gives retiming and RC sectors; Section 4 proves the finite separation. Sections 5 and 6 develop completions, heights and balanced loads. Section 7 states the arithmetic interfaces, with full proofs and ancillary counts in the technical supplement. Section 8 records limitations and evidence access. Earlier escapes and finite local exclusions remain in the same complete PDF.

\section{Construction, the two-family selector, and finite chambers}

\subsection{Imported construction and normalized coordinates}
\label{sec:base}

Let $\A$ be an alphabet of cardinality $q=2m$, with a fixed-point-free
involution $a\mapsto\bar a$.  For a word $w=w_0\cdots w_{k-1}$, define
\[
  \RC(w)_j=\overline{w_{k-1-j}}.
\]
The directed vertex de Bruijn graph $B(q,k)$ has vertex set $\A^k$ and an arc
$u\to v$ when $u_1\cdots u_{k-1}=v_0\cdots v_{k-2}$.  A decycling set is a
set of vertices whose deletion leaves a directed acyclic graph.  An ordinary
minimum decycling set is abbreviated to MDS.

Rotation $R(w_0\cdots w_{k-1})=w_1\cdots w_{k-1}w_0$ partitions $\A^k$ into
pure cycling registers (PCRs).  Their number is the necklace count
\begin{equation}
  N_q(k)=\frac1k\sum_{d\mid k}\varphi(d)q^{k/d}.
  \label{eq:necklace-count}
\end{equation}
Every MDS has size $N_q(k)$ and contains exactly one distinct representative
from each PCR~\cite{Mykkeltveit1972,ChamparnaudHanselPerrin2004}.  The converse
is false: a one-per-PCR set can leave a cycle that traverses multiple PCRs.

We use the line-graph representation.  A length-$k$ word is the labelled arc
\[
  \tail(w)=w_0\cdots w_{k-2}\longrightarrow
  \head(w)=w_1\cdots w_{k-1}
\]
of $B(q,k-1)$.  For an integer function $f$ on lower states, set
\begin{equation}
  (\nabla f)(w)=f(\tail(w))-f(\head(w)).
  \label{eq:gradient}
\end{equation}

Let $k\ge4$ be even.  Choose distinct positive magnitudes
$\beta_1,\ldots,\beta_m$ and label each complement pair so that
\[
  s(a_i)=\beta_i,\qquad s(\bar a_i)=-\beta_i.
\]
Thus $s$ is real, injective, nonzero, and antisymmetric.  Put
$\zetaK=e^{2\pi i/k}$ and
\begin{align}
  P_s(w)&=\sum_{j=0}^{k-1}s(w_j)\zetaK^{j+1},                            \label{eq:embedding}\\
  W_s(w)&=\sum_{j=0}^{k-1}s(w_j),                                        \label{eq:weight-sum}\\
  \lambda_s(u)&=\sum_{j=0}^{k-2}s(u_j)
       \sin\!\left(\frac{2\pi(j+1)}k\right).                            \label{eq:lambda}
\end{align}
The weighted seed $M_0$ selects, on every nonzero embedded PCR, the negative
real vertex if present and otherwise the unique strict lower-to-upper
crossing.  On a zero-embedding PCR it uses the fixed deterministic
reverse-complement-equivariant tie rule of~\cite{Babanskyy2026Parity}.

For a lower word $u$, define
\begin{align}
  \psi_s(u)&=\sum_{j=0}^{k-2}s(u_j)(\zetaK^{j+1}-1),                     \label{eq:psi}\\
  r_s(u)&=\operatorname{Re}\psi_s(u),                                    \label{eq:midpoint}\\
  U_s&=\{u:\lambda_s(u)>0\},\qquad \vartheta(u)=\RC(u).                  \label{eq:positive-support}
\end{align}
Fix a lexicographic order on lower words and put
\begin{equation}
  \begin{aligned}
  a_s(u)=1\quad\Longleftrightarrow\quad&
  u\in U_s\ \text{and}\\
  &\bigl(r_s(u)<0\ \text{or}\ [r_s(u)=0\ \text{and}\ u<\vartheta(u)]\bigr).
  \end{aligned}
  \label{eq:as}
\end{equation}

We use the following theorem as an imported interface.

\begin{theorem}[Imported parity-selector interface]
\label{thm:imported-selector}
For every fixed-point-free complemented alphabet and every even $k\ge4$,
the seed $M_0$ is an ordinary MDS.  The function
\begin{equation}
  m_s(w)=m_0(w)+a_s(\tail(w))-a_s(\head(w))                               \label{eq:terminal-selector}
\end{equation}
is the indicator of a literal reverse-complement-invariant ordinary MDS.
The construction and proof require only real linearity, injectivity,
nonvanishing, and antisymmetry of $s$.
\end{theorem}

The seed statement is Theorem~4.3, the weighted selector is Theorem~6.3,
and its literal reverse-complement invariance and minimum-cardinality
consequences are Theorem~7.2 and Corollary~7.3 of
\cite{Babanskyy2026Parity}.  Their legal-descent and acyclicity proofs are not
repeated here.  We use only the formulas above and the fact that every
weight-dependent branch is a sign or zero test of an explicitly named real
linear form.

\subsubsection{Residual length convention}
Throughout, $L(M)$ counts edges in $B(q,k-1)-M$, viewing selected
length-$k$ words as arcs. Its line graph is $B(q,k)\setminus M$.
When $L(M)\ge1$, the longest upper residual path has $L(M)-1$ edges.
A longest word avoiding selected $k$-mers has $L(M)+k-1$ letters.

\subsubsection{Component notation}

For each letter write
\[
  s(x)=\sum_{i=1}^m \beta_i\varepsilon_i(x),
  \qquad \varepsilon_i(x)\in\{-1,0,1\},
\]
with exactly one nonzero component.  Define
\begin{align}
  X_i(w)&=\sum_{j=0}^{k-1}\varepsilon_i(w_j)\zetaK^{j+1},                 \label{eq:Xi}\\
  L_i(u)&=\sum_{j=0}^{k-2}\varepsilon_i(u_j)
    \frac{\sin(2\pi(j+1)/k)}{\sin(2\pi/k)}.                             \label{eq:Li}
\end{align}
Then
\begin{equation}
  P_s(w)=\sum_i\beta_iX_i(w),\qquad
  \lambda_s(u)=\sin(2\pi/k)\sum_i\beta_iL_i(u).                         \label{eq:component-decomp}
\end{equation}
If $K_k=\Q(\zetaK)$ and $K_k^+=\Q(\zetaK+\zetaK^{-1})$, then
$X_i(w)\in K_k$ and $L_i(u)\in K_k^+$.  The normalization by the common
positive sine in~\eqref{eq:Li} is essential; the sine itself need not lie in
the real cyclotomic subfield used for the coefficient test.

\subsection{Only two families are needed for the terminal}\label{ext:sec:two}
Write $V_m=\{\pm e_1,\ldots,\pm e_m\}$ for the signed one-hot
alphabet. For DNA take $T=e_1,A=-e_1,G=e_2,C=-e_2$ and
$\pi_\rho(h,l)=\rho h+l$. Structural vanishing means componentwise
vanishing. All path lengths below count edges of the lower residual
$D_s=B(q,k-1)-M_s$.
Let $w:u\to v$ be a lower-graph arc, $\alpha=2\pi/k$, and $b(w)$ the fixed zero-PCR seed membership rule, used only when $P_s(w)=0$.

\begin{theorem}[Two-family selector]\label{ext:thm:two}
For every admissible weight map and even $k\ge4$,
\[
 m_0(w)=
 \begin{cases}
 b(w),&\lambda_s(u)=\lambda_s(v)=0,\\
 1,&\lambda_s(u)\le0<\lambda_s(v),\\
 0,&\text{otherwise}.
 \end{cases}
\]
Consequently the signs of the two lower-word families $\lambda_s,r_s$, together with the frozen combinatorial tie rules, determine the seed, midpoint ideal, terminal, and labelled residual graph.
\end{theorem}
\begin{proof}
The suffix letter has exponent $k$ and contributes no imaginary part, so
\[
\lambda_s(u)=\Im P_s(w),\qquad
\lambda_s(v)=\Im(e^{-i\alpha}P_s(w)).
\]
Writing $P_s(w)=x+iy$, the second coordinate equals $y\cos\alpha-x\sin\alpha$. Since $\sin\alpha>0$, both lower coordinates vanish exactly when $x=y=0$. If $y=0$ and the embedding is nonzero, the next imaginary coordinate is positive exactly when $x<0$. This is the negative-real seed branch. Otherwise the seed is the strict lower-to-upper crossing, giving the displayed rule. The midpoint indicator remains
\[
a_s(u)=1\iff\lambda_s(u)>0\ \text{and}\
[r_s(u)<0\ \text{or}\ (r_s(u)=0\text{ and }u<\RC(u))].
\]
Substitute into $m_s(w)=m_0(w)+a_s(u)-a_s(v)$.
\end{proof}
This is a sufficient decision interface, not a claim that arbitrary raw seed-real signs can be recovered everywhere. The five-role certificate catalogue remains useful for classification and audit. The five-role trace is not an irredundant decision interface: the identities above supply the explicit aliases.

\begin{corollary}[Symmetry compression]\label{ext:cor:compression}
Let $Z^{\rm str}_\lambda$ count globally structural lower-lambda words. The terminal is determined by at most
\[
\frac{q^{k-1}-Z^{\rm str}_\lambda}{2}
\]
labelled real-form occurrences, in addition to the structural registry and fixed ties.
\end{corollary}
\begin{proof}
Let $C$ complement letters and $J$ reverse positions. The pairs $(\lambda,r)$ transform under $1,C,J,CJ$ with signs $(+,+),(-,-),(-,+),(+,-)$ respectively. A $J$-fixed lower word is palindromic and has componentwise zero lambda. Neither $C$ nor $CJ$ fixes an odd-length word over a fixed-point-free complemented alphabet. Thus the nonstructural-lambda lower words form free four-element orbits. Retain $\lambda$ and $r$ at one representative per orbit and restore all signs. A globally structural-lambda word always has $a_s=0$, so its midpoint sign is unnecessary.
\end{proof}
For DNA at $k=4,6,8$, the bound is respectively $24,440,7904$. These are occurrence counts before proportional-form deduplication, not minimum hyperplane counts.

\subsection{Complete decision covectors and terminal chambers}
\label{sec:covectors}

At fixed $\A$ and $k$, the selector has finitely many labelled branch
occurrences.  We retain the occurrence tags rather than deduplicating
coincident linear forms.  This makes branch completeness auditable.

\begin{definition}[Complete decision catalog]
\label{def:decision-catalog}
The catalog $\mathcal D_{\A,k}$ contains every weight-linear real form tested
by the deterministic construction, with its labelled word, rotation, and
branch role.  The roles are:
\[
  \role{seed-real},\quad \role{seed-imag},\quad
  \role{embedding-zero},\quad \role{lower-lambda},\quad
  \role{lower-midpoint}.
\]
The embedding-zero role records both real coordinates needed to decide
$P_s(w)=0$.  A form that is identically zero in weight space is retained as a
structural tie and is not treated as a hyperplane.  The \emph{complete
covector} $\sigma(s)$ is the sign in $\{-,0,+\}$ of every nonidentically-zero
catalog occurrence, together with the structural-tie registry.
\end{definition}

The catalog can be exponentially large in $k$; this section claims
finiteness and completeness, not a small irredundant arrangement.

\begin{theorem}[Terminal sign-covector factorization]
\label{thm:terminal-covector}
Fix a complemented alphabet, even $k\ge4$, the deterministic zero-PCR rule,
and the lexicographic midpoint tie rule.  If two admissible weight maps $s,t$
have the same complete decision covector, then they have identical:
\begin{enumerate}
  \item seed indicators and zero-PCR representatives;
  \item positive lower support and midpoint ideal;
  \item terminal indicators $m_s=m_t$ word by word;
  \item labelled residual digraphs; and
  \item deterministic statistics computed from those labelled digraphs.
\end{enumerate}
Consequently the complete terminal payload is constant on every relatively
open face of the realizable arrangement defined by $\mathcal D_{\A,k}$ and is
invariant under positive scaling of all magnitudes.
\end{theorem}

\begin{proof}
The signs of the tagged seed-real and seed-imag occurrences determine the
negative-ray and strict-crossing branches on every nonzero PCR.  The paired
coordinates tagged embedding-zero determine exactly which PCRs use the
fixed, weight-independent zero rule.  Hence the seed indicators agree.

The lower-lambda signs determine the same set $U_s=U_t$.  On that set, the
lower-midpoint signs, followed only when zero by the fixed lexicographic rule,
determine the same function $a_s=a_t$.  Substitution in the endpoint formula
\eqref{eq:terminal-selector} gives $m_s=m_t$ on every labelled word.  Deleting
the same labelled vertices gives the same residual digraph, so any
deterministic statistic of it is identical.

The sign covectors are constant on relatively open faces of a finite real
hyperplane arrangement~\cite{BjornerEtAl1999}.  Every catalog form is
homogeneous of degree one in the magnitudes, so multiplication by a positive
scalar preserves all signs and all tie decisions.
\end{proof}

The five-role trace is sufficient but not irredundant.
\Cref{ext:thm:two} reduces it to two lower-word families with fixed ties.
Equal aggregate zero counts alone still do not determine the terminal.

\begin{remark}[Resonance strata versus terminal strata]
\label{rem:resonance-terminal-strata}
The resonance stratification records only which selector equalities vanish.
The terminal decision arrangement records the full sign of every labelled
catalog occurrence.  It therefore refines the resonance stratification:
equal zero loci need not determine equal seed choices, midpoint ideals, or
terminals.  The bounded atlas of \Cref{prop:finite-atlas} exhibits strict
refinement in its declared rows; no all-order irredundancy claim is inferred
from that finite witness.
\end{remark}

\begin{corollary}[Exact one-parameter DNA diagram]
\label{cor:dna-phase}
For DNA weights
\begin{equation}
  s(A)=-\rho,\quad s(C)=-1,\quad s(G)=1,\quad s(T)=\rho,
  \qquad \rho>1,                                                        \label{eq:dna-weights}
\end{equation}
every catalog form is $a\rho+b$ with real algebraic coefficients $a,b$.
After structural forms are removed, the exact phase diagram is the ordered
finite set of realized critical ratios $-b/a>1$, the intervening open
intervals, and the critical points evaluated with the frozen tie rules.  The
complete terminal payload is constant on every such cell.
\end{corollary}

\begin{proof}
Every selector form is real-linear in the weight table.  Substitution of
\eqref{eq:dna-weights} leaves an affine function of $\rho$.  A nonzero affine
form can change sign only at its unique root.  Exact algebraic comparison
orders the finitely many admissible roots.  The conclusion follows from
\Cref{thm:terminal-covector}; point cells are kept separate because their
zero branches need not agree with either adjacent interval.
\end{proof}

This corollary proves a complete diagram only after the entire catalog has
been generated.  Omitting a branch family can merge cells whose terminals
are different.

\section{Retiming and reverse-complement sectors}

\subsection{Integer retiming and reverse-complement components}
\label{sec:retiming}
The ordinary statements in this section assume $q\ge2$ and $k\ge2$;
the RC statements have the additional hypotheses specified below.
This section works on $G=B(q,k-1)$, with lower vertices and
length-$k$ arcs, including loops. Write $m=\ind_M$ for an ordinary
MDS. A complete move at a residual source $u$ exchanges all
incoming and outgoing arcs; its indicator change is
$\nabla\ind_u$. Inverse moves act at residual sinks.
Let $\CF(M)$ denote the component generated by these moves,
allowing non-RC intermediate MDS.

\begin{lemma}[Classical component interface]\label{lem:move-component}
Two MDS $M,N$ belong to the same ordinary component if and only if
\[
 \ind_N=m+\nabla f\quad\text{for an integer function }f.
\]
Thus $m(Q)=\sum_{e\in Q}m(e)$ is constant on each directed cycle
throughout the component.
\end{lemma}
\begin{proof}
A move adds a unit gradient, and gradients telescope on cycles.
Conversely normalize $\min f=0$. If its maximum $h$ is positive,
choose a source $u$ of the current residual induced on $\{f=h\}$.
An incoming residual arc from a lower level would give
$\ind_N(v\to u)=f(v)-h<0$. Hence $u$ is a source of the entire
residual and a complete move is legal. A new cycle is impossible:
after the exchange no residual arc leaves $u$. For each letter,
$au$ and $ua$ lie in the same PCR, so the one-per-PCR condition
makes the exchange Boolean and preserves cardinality.
A homopolymer loop stays selected and has zero gradient.
Replace $f$ by $f-\ind_u$. Its sum decreases and stays nonnegative,
so iteration reaches $N$.
\end{proof}
The complete-move and cycle-invariant framework is due to
Mar\c cais, DeBlasio and Kingsford
\cite[Sections 4--5]{MarcaisDeBlasioKingsford2024}.
The proof above fixes the gradient sign and the constructive scheduler.

\begin{lemma}[Short separation]\label{lem:short-separation}
Different ordinary components are separated by a simple directed
cycle of length at most $2k-1$ whose selected-arc counts differ.
\end{lemma}
\begin{proof}
Let $d=\ind_N-\ind_M$ and root the graph at $o=a^{k-1}$.
Choose $A_u:o\to u$ by appending $u$ and $B_u:u\to o$ by
appending $a$; both have length at most $k-1$. Put
$p(u)=\sum_{A_u}d$. If some closed walk $A_uB_u$ has nonzero
sum, its length is at most $2k-2$. Otherwise
$\sum_{B_u}d=-p(u)$, and $A_ueB_v$ has sum
$p(u)+d(e)-p(v)$ for $e:u\to v$. If all these sums vanished,
$d=\nabla(-p)$, contradicting \Cref{lem:move-component}.
A nonzero closed walk of length at most $2k-1$ therefore exists.
Decomposing it into simple cycles leaves at least one with
nonzero sum and no greater length.
\end{proof}

\subsubsection{The cycle ratio determines the ordinary optimum}
Define
\[
 R(M)=\max_{Q\text{ simple directed cycle}}\frac{|Q|}{m(Q)}.
\]
Every denominator is positive because $M$ meets every cycle.

\begin{theorem}[Unit retiming]\label{thm:unit-retiming}
For every integer $T\ge1$, the following are equivalent:
\begin{enumerate}
\item Some $N\in\CF(M)$ has $L(N)\le T-1$.
\item There is an integer function $H$ satisfying
\begin{equation}
 H(v)-H(u)\ge1-Tm(e)\qquad(e:u\to v).
 \label{eq:clock}
\end{equation}
\item Every simple directed cycle $Q$ satisfies $|Q|\le Tm(Q)$.
\end{enumerate}
Consequently
\[
 \boxed{\min_{N\in\CF(M)}L(N)=\ceil{R(M)}-1.}
\]
\end{theorem}
\begin{proof}
Given $N$ and $\ind_N=m+\nabla f$, let $h$ be its longest-path
rank, with values between zero and $T-1$. Then $H=h-Tf$
satisfies \eqref{eq:clock}, on both selected and residual arcs.

Conversely divide any integer solution as $H=Ta+h$, with
$0\le h<T$, and set $f=-a$, $m'=m+\nabla f$. The inequality is
\[
 h(v)-h(u)+Tm'(e)\ge1.
\]
Since $h(v)-h(u)\le T-1$, the integer $m'(e)$ is nonnegative.
Each PCR has sum one: the gradient telescopes. The PCRs partition
all arcs, so $m'$ is Boolean. On each zero arc $h$ strictly
increases, giving a DAG of length at most $T-1$ and exactly one
selected arc per PCR. Thus $m'$ is an MDS in the required
component.

Summing \eqref{eq:clock} proves necessity of the cycle inequalities.
For sufficiency give arcs weight $1-Tm(e)$ and add a source with
zero arcs to every vertex. With no positive cycle, a maximum-weight
walk can have its cycles deleted without loss. Maximum walk
weights from the source are finite integers and satisfy
\eqref{eq:clock}. Closed walks decompose into simple cycles.
The smallest feasible integer $T$ is $\ceil{R(M)}$.
\end{proof}
This is a specialization of classical retiming
\cite{LeisersonSaxe1991}. The proof is self-contained; its
MDS-specific step is that nonnegative retiming and one unit per
PCR force Boolean arc values. Bellman--Ford gives
$O(|V||E|)$ integer relaxations per feasibility test; binary search
on $1\le T\le|V|$ finds the optimum. This is polynomial in the
explicit graph, whose size is exponential in $k$, and is distinct
from the direct word-query theorem.

A simple cycle with $r$ selected arcs gives the lower bound
$\ceil{|Q|/r}-1$ throughout a component: its $r$ residual stretches
have total length $|Q|-r$. In particular a one-hit cycle of length
$h+1$ and an attainer of length $h$ certify the component optimum.

\subsubsection{An integer rank with prescribed mate sum}
For the RC results assume $q$ and $k\ge4$ are even, with
fixed-point-free alphabet complement. Then $\theta=\RC$ on lower
vertices is fixed-point-free and reverses arcs.

\begin{lemma}[Bounded autodual rank]\label{lem:autodual-rank}
If a finite DAG has such an involutive antiautomorphism and
longest path at most an integer $c\ge0$, it has an integer rank
$h:V\to\{0,\ldots,c\}$ with
\[
 h(\theta v)=c-h(v),\qquad h(v)-h(u)\ge1\quad(u\to v).
\]
\end{lemma}
\begin{proof}
Let $d(v)$ be the longest path ending at $v$. The half-integral
rank $r(v)=(d(v)+c-d(\theta v))/2$ lies in $[0,c]$, has mate
sum $c$, and increases by at least one on every arc.
Keep its integer values; round half-integers below $c/2$ down
and those above up. For half-integers exactly at $c/2$, choose
opposite rounding in each mate pair. There are no edges between
two such central vertices. For two half-integral endpoints on
the same side the rounding agrees; across the center it
increases the gap, with the worst central choice preserving it.
For one integer endpoint the original gap is at least $3/2$,
and loses at most $1/2$. Thus all final gaps are at least one.
\end{proof}

If $M,N$ are RC and $\ind_N=m+\nabla f$, then
$f(v)+f(\theta v)=C$ is constant, by comparing mate arcs.
Adding an integer constant to $f$ changes $C$ by an even number.
The two parity sectors relative to $M$ are denoted
$\mathcal C_\epsilon(M)$, $\epsilon\in\{0,1\}$, normalizing
$f+f\circ\theta=\epsilon$.

\begin{theorem}[RC retiming in a fixed sector]\label{thm:rc-retiming}
There is $N\in\mathcal C_\epsilon(M)$ with $L(N)\le T-1$ if and
only if an integer solution of \eqref{eq:clock} satisfies
\[
 H(v)+H(\theta v)=c_\epsilon,\qquad
 c_\epsilon=T-1-T\epsilon.
 \tag{RC}
\]
It reconstructs $N$ by $f(v)=-\floor{H(v)/T}$ and
$\ind_N=m+\nabla f$.
\end{theorem}
\begin{proof}
For necessity take the rank from \Cref{lem:autodual-rank} with
$c=T-1$ and set $H=h-Tf$. Conversely write $H=Ta+h$, $0\le h<T$.
Its mate sum is congruent to $-1$ modulo $T$, so the sum of
the two remainders is $T-1$, also when $T=1$. Hence
$a+a\circ\theta=-\epsilon$ and $f+f\circ\theta=\epsilon$.
The ordinary proof gives a Boolean MDS; this constant mate sum
makes its gradient RC invariant.
\end{proof}

Given an ordinary integer solution $d$ of \eqref{eq:clock}, set
\[
 H_*(v)=\frac{d(v)-d(\theta v)+c_\epsilon}{2}.
\]
It is a half-integral solution with the required mate sum. Let
$K_*$ consist of tight arcs
$H_*(v)-H_*(u)=1-Tm(e)$ between half-integral vertices.

\begin{theorem}[Integral feasibility by tight components]
\label{thm:rc-rounding}
The system \eqref{eq:clock} and (RC) has an integer solution
if and only if no strongly connected component of $K_*$
contains both $v$ and $\theta v$.
\end{theorem}
\begin{proof}
If tight paths go both ways between $v$ and $\theta v$, their
weights force every feasible solution to have the same difference
$H(\theta v)-H(v)$ as $H_*$. The mate sum then forces
$2H(v)=2H_*(v)$, an odd integer, a contradiction.

Otherwise the strongly connected components of $K_*$ come in
distinct mate pairs. Number the condensation topologically by $i$.
Round a half-integer up exactly when
$i([v])>i([\theta v])$, otherwise down, leaving integers fixed.
Mate roundings are opposite. A tight edge cannot round its tail
up and head down: that would require
\[
 i([\theta u])<i([u])\le i([v])<i([\theta v])
                    \le i([\theta u]).
\]
A nontight edge with two half-integral endpoints has slack at
least one and loses at most one. With one half-integral endpoint
it has slack at least $1/2$ and loses at most $1/2$.
Thus all inequalities and mate sums survive.
\end{proof}
The tight-component integrality mechanism has a classical UTVPI
antecedent in Lahiri--Musuvathi \cite[Section 4.2]{LahiriMusuvathi2005}.
Here the prescribed mate sum and PCR reconstruction implement it
for Boolean minimum decycling sets.

\begin{corollary}[At most one unit of parity cost]\label{cor:parity-cost}
Let $T_0=\ceil{R(M)}$. Both RC sectors are nonempty and
\[
 \min_{N\in\mathcal C_\epsilon(M)}L(N)\in\{T_0-1,T_0\}.
\]
If $R(M)$ is nonintegral, both optima equal $T_0-1$.
\end{corollary}
\begin{proof}
For $T>R(M)$ every cycle has strictly negative clock weight,
so the tight graph is acyclic. Its components are singletons,
none containing a mate pair. Apply \Cref{thm:rc-rounding} at
$T=T_0$ when noncritical, otherwise at $T=T_0+1$.
The ordinary optimum supplies the lower bound.
\end{proof}
\Cref{prop:sharp-parity} supplies an example attaining the extra
unit in one prescribed sector.

\subsubsection{Exactly two paired-move components}
A paired RC step is a complete move at $u$ and its inverse at
$\theta u$, with disjoint incident supports. RC is required
after the compound step, not after its first half.

\begin{theorem}[Exactly two RC sectors]\label{thm:two-rc-sectors}
Every ordinary component containing an RC MDS has exactly two
components under paired RC steps. They are the two parity sectors.
In one sector, if $\ind_N-\ind_M=\nabla g$ and
$g\circ\theta=-g$, the paired-step distance is
\[
 d_{\rm pair}(M,N)=\tfrac12\sum_v|g(v)|.
\]
Between different sectors the membership of every RC-fixed
length-$k$ word is reversed.
\end{theorem}
\begin{proof}
Both sectors exist by \Cref{cor:parity-cost}. In a single sector
the difference potential has a unique integer antisymmetric
centering $g$. If its maximum is $h>0$, choose a residual source
$u$ on that level as in \Cref{lem:move-component}. Its mate is a
sink at level $-h$. An edge between them would have gradient
$\pm2h$, impossible as the difference of two Boolean indicators.
Their stars are disjoint and the paired move is legal. It replaces
$g$ by $g-\ind_u+\ind_{\theta u}$, reducing its norm by two.
Iteration gives the asserted length; every paired step changes
the norm towards the target by at most two, proving optimality.
Paired steps preserve parity. For a fixed arc $e:u\to\theta u$,
\[
 \ind_N(e)-m(e)=2f(u)-\epsilon.
\]
It is zero for $\epsilon=0$ and $\pm1$ for $\epsilon=1$.
Such words exist at even order, so the sectors are distinct.
\end{proof}
Within the weight-selector family a fixed periodic word
$(a\bar a)^{k/2}$ always has the same frozen zero-PCR membership.
Thus two terminals in the same ordinary component lie in the
same paired sector. The second sector need not be realized by weights.

\begin{proposition}[Components encountered by the DNA family]
\label{prop:family-components}
At $k=4,6,8$ the fixed labelled DNA family $\mathcal W$ with fixed $A<C<G<T$ ties encounters respectively
$1,3,21$ ordinary components, and the same numbers of paired
components. At $k=8$ its component diagram consists of the eleven
intervals and ten distinct points cut out by
\[
\begin{gathered}
 (1+2\sqrt2)/3,\ \sqrt2,\ (5+4\sqrt2)/7,\ (3+6\sqrt2)/7,\
 2\sqrt2-1,\\
 1+\sqrt2,\ 3,\ 1+2\sqrt2,\ 3+2\sqrt2,\ 5+4\sqrt2 .
\end{gathered}
\]
Exactly ten fixed homogeneous linear sign forms suffice and are
necessary to identify this component.
\end{proposition}
\begin{proof}[Exact certificates]
The atlas covers every real ratio $\rho>1$ in $\mathcal W$. Cut-potential normal forms
classify its 199 strata; literal paired moves join each to its
assigned representative. The replay checks 3857 compound steps.
Every pair of distinct classes has a separating cycle: three at
$k=6$ and 210 at $k=8$, all of length at most $2k-1$.
These are positive and negative certificates, not an assumption
that a search found all paths. The component index is
$2\#\{r<\rho\}+\ind_{\rho\text{ is a listed root}}$.
A fixed linear form can have only one normalized root;
each listed wall is indispensable and one lambda form per root
suffices. The periodic anchor proves that the same classification
holds for paired moves inside the family.
\end{proof}
This classifies components encountered by the selector, not all
components in the graph. As a small independent boundary check,
binary order four has six RC MDS in three ordinary components;
all six are isolated under paired moves. Parity cannot be discarded.

\section{The certified 141/107 component separation}
Throughout the DNA atlas and weighted-component statements in this section, the parameter domain is exactly $\mathcal W$, with fixed labels and $A<C<G<T$ ties. The complete atlas does not classify other labelled antisymmetric weight maps.

\subsection{The complete fixed-family order-eight atlas}
The selector reduction of \Cref{ext:thm:two} makes the exact chamber classification finite. The wall-locality and mixed-wall formulas are \Cref{thm:regular-wall,thm:mixed-wall}; their technical arguments and the small-order regression are retained in the supplement (\Cref{sec:finite-atlas,sec:walls-atlas}). The component coverage is \Cref{prop:family-components}. We now give the complete fixed-$\mathcal W$ atlas, followed directly by its component optima and the separate 107 construction.

The alphabet is $A<C<G<T$ with weights $(-\rho,-1,1,\rho)$,
$\rho>1$. Zero-PCR ties are fixed: the smallest RC-fixed word in
a stable PCR, and the smallest word in a paired union together
with its RC mate.

Here is an explicit finite reduction for the root list. Let $V=\{\pm
e_1,\pm e_2\}$ and $D=V+V$, a nine-element alphabet. For a lower
word of seven letters write
\[
 x_1=v_0+v_6,\quad x_2=v_1+v_5,\quad
 x_3=v_2+v_4,\quad z=v_3.
\]
Its vector midpoint form satisfies
\[
 2r=\sqrt2(x_1-x_3)-2(x_1+x_2+x_3+2z).
\]
Enumerating $D^3\times V$ is exhaustive and positionally reversible.
For lambda use the same word, with $d_i$ the three paired differences:
$\lambda=(d_1+\sqrt2d_2+d_3)/\sqrt2$.
An affine scalar form $(a+c\sqrt2)\rho+b+d\sqrt2$ has, when its
slope is nonzero, the unique root
\[
 \rho=\frac{-ab+2cd+(bc-ad)\sqrt2}{a^2-2c^2}.
\]
Activity must be tested on one and the same positional word; independently
choosing pair sums and pair differences would be an invalid relaxation.

\begin{theorem}[Complete DNA terminal atlas]\label{thm:complete-atlas}
At $k=8$ there are exactly 86 distinct terminal walls in $\rho>1$:
87 open intervals and 86 point strata. They give 114 different
labelled terminal sets. All 86 walls separate different adjacent
terminals; at 27 walls the point is a third terminal, and at the
other 59 it equals one side. Each terminal has 8230 words.
The minimum number of a fixed dictionary of homogeneous linear
forms whose ternary signs determine the terminal is exactly 86.
\end{theorem}
\begin{proof}[Exact certificates and real-parameter reduction]
The reduction above enumerates every candidate; the exact comparison
and activity filters produce 86 midpoint roots, including all ten
lambda roots. The certificate stores each root and a realizing
word. On each open interval all signs are fixed, and structural
ties are fixed, so \Cref{ext:thm:two} proves constancy for every real
ratio, including transcendental ratios. Rational representatives
are chosen by exact dyadic bisection; point roots are evaluated
in $\Q(\sqrt2)$.

The producer and a separate verifier compare all membership bits;
the latter reconstructs the original seed in $\Q[X]/\Phi_8$.
Integer levels certify acyclicity, and explicit paths certify the
reported longest lengths. PCR and RC checks are literal. Terminals
are grouped by equality of bit vectors, not by assuming hash
injectivity. A separating word at each wall proves necessity.
A nonzero homogeneous linear form has at most one root on the
normalized line, so at least one form per indispensable wall is
necessary. Conversely one midpoint form at each of the 86 roots
distinguishes all strata. The files and replay commands are listed
in \pathfile{evidence/extended/README.md}.
\end{proof}
The minimum 86 concerns a fixed linear sign dictionary. It is not a
lower bound for adaptive queries, arbitrary nonlinear encodings,
or graph isomorphism classes.

\subsection{The optimum over the weighted component union}
\label{sec:weighted-component-union}
The complete atlas and \Cref{prop:family-components} supply 21
ordinary components at $k=8$. These are only the components
encountered by $\mathcal W$, with fixed labels and ties.
The next result optimizes their complete union, rather than only the
terminals of $\mathcal W$. \Cref{thm:construction-107} then separates this union
from the wider RC MDS space.

\begin{proposition}[Exact optima in the 21 components]
\label{prop:component-optima}
In each row of \Cref{tab:component-optima}, the ordinary optimum
and both RC-sector optima equal the displayed value. Hence the
minimum over the union of these entire components encountered by $\mathcal W$ is 141.
\end{proposition}
\begin{proof}[Exact certificates]
For each component, a simple cycle with one selected arc gives
the lower bound throughout that component. Two explicit MDS,
one per RC sector, attain it. The checker verifies the clock
inequalities, mate sums, gradients, Boolean membership, every PCR,
RC, ranks, paths and cycle intersections. A separate sink-removal
dynamic program confirms each length. The 42 sector solutions
are also reconstructed from ordinary clock solutions by tight-SCC
rounding. The proof does not enumerate each entire component.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrr}
\toprule
Component & Base row & Best weighted & Component optimum & Cycle/hits\\
\midrule
0 & c000 &161&161&162/1\\
1 & c015 &157&157&158/1\\
2 & c016 &153&153&154/1\\
3 & c027 &153&153&154/1\\
4 & c028 &149&149&150/1\\
5 & c037 &149&149&150/1\\
6 & c038 &149&149&150/1\\
7 & c045 &147&143&144/1\\
8 & c046 &149&149&150/1\\
9 & c055 &161&157&158/1\\
10& c056 &147&147&148/1\\
11& c077 &163&161&162/1\\
12& c078 &145&145&146/1\\
13& c093 &141&141&142/1\\
14& c094 &141&141&142/1\\
15& c109 &155&155&156/1\\
16& c119 &143&143&144/1\\
17& c129 &163&161&162/1\\
18& c130 &143&143&144/1\\
19& c151 &155&155&156/1\\
20& c152 &161&161&162/1\\
\bottomrule
\end{tabular}
\caption{DNA $k=8$. Row identifiers have prefix \texttt{k8\_}.
The optimum is attained in both paired RC sectors.}
\label{tab:component-optima}
\end{table}
Thus no sequence of complete moves and inverses starting at a
terminal of $\mathcal W$ can go below 141, even if RC is abandoned in
the intermediate states. Changing component is necessary.
The corresponding small regression optima are 17 at $k=4$ and
$63,65,57$ for the three $k=6$ components.

\subsection{Sharp parity cost and a shorter DNA construction}
\label{sec:construction-107}
The atlas of $\mathcal W$ is a starting family within the space of MDS. Other labelled antisymmetric weight maps are not classified here.
We now give finite witnesses outside it. All lengths in this and the
following sections count residual arcs in $B(q,k-1)$.

\begin{proposition}[The one-unit sector cost is attained]
\label{prop:sharp-parity}
For DNA at $k=8$ there is an RC MDS $M_*$ whose ordinary component
optimum is 124, while the optima in $\mathcal C_0(M_*)$ and
$\mathcal C_1(M_*)$ are respectively 125 and 124.
\end{proposition}
\begin{proof}[Proof with finite witnesses]
The directory \pathfile{evidence/advances/r1/witnesses/} supplies
\pathfile{Mstar125.words.txt} and \pathfile{M124_sector1.words.txt},
each an RC set of 8230 words.
Direct DAG reconstruction gives lengths 125 and 124. Their difference
is the integer gradient stored in
\pathfile{r1/certificates/retiming_Mstar125_to_M124.json}, whose mate
sum is odd, so they are in the indicated sectors of one component.

The parity certificate supplies a residual path $P:A^7\leadsto T^7$
of length 71 and a return path $Q$ of length 54 containing exactly
one selected arc of $M_*$. Their concatenation is a simple cycle
of length 125 with one selected arc. It gives the ordinary lower
bound 124. At period $T=125$, the two clock inequalities force
\[
 H(T^7)-H(A^7)=71.
\]
Sector zero requires $H(T^7)+H(A^7)=124$, hence
$2H(A^7)=53$, impossible for an integer clock. The length-125
endpoint attains the next possible value, whereas the other endpoint
attains 124. The independent verifier checks all arc differences,
both paths, the cycle and both DAGs.
\end{proof}
This resolves sharpness for a prescribed sector. It does not show that
the union of the two RC sectors ever has a worse optimum than the
ordinary component.

\begin{theorem}[Certified DNA upper bound 107]
\label{thm:construction-107}
There is an RC DNA MDS $M_{107}$ of cardinality 8230 with
$L(M_{107})=107$. Its ordinary component has exact optimum 107.
Consequently the global RC MDS optimum at $k=8$ is at most 107.
The upper-graph residual has length 106; a longest avoiding DNA
word has 114 letters, and every DNA word of length 115 contains
a selected eight-letter window.
\end{theorem}
\begin{proof}[Exact certificates]
The canonical witness is \pathfile{r5/witnesses/M107.words.txt}.
Its sorted ASCII lines, including the final newline, have SHA-256
\begin{center}\ttfamily\small
4e0c44d87ea9782f261cf3ed2c0e918784fa404bbf0f57041b494509ff7d5edc.
\end{center}
The checker enumerates all 65,536 arcs and 16,384 vertices, verifies
RC and one selection in each of the 8230 PCRs, and checks a rank
in $[0,107]$ increasing along each residual arc. A residual path
of 107 arcs attains the bound. A simple cycle of 108 arcs has
exactly one selected arc, proving the component lower bound by
\Cref{thm:unit-retiming}. Both path and cycle are included in
\pathfile{r5/certificates/M107.json}. The length conversions follow
from overlapping consecutive eight-letter words.
\end{proof}

Earlier component-optimal endpoints and their one-hit cycles are retained
in the companion; the first explicit escape is described in
\Cref{sec:construction-131}. A four-witness panel at length 107 certifies
two ordinary components with both parity sectors represented in each.
The complete stable fibre in \Cref{prop:stable-fibre} supplies further
components. Neither finite panel exhausts the global component space.

The 108-cycle forces any improvement to $L\le106$ to meet that
cycle at least twice, hence to leave this ordinary component.
Changing the intersection with one old critical cycle is only a
necessary condition: \Cref{prop:local-exclusions} includes examples
where all old critical cycles are repaired but the result is cyclic
or belongs to a component with a worse optimum.

\section{Completions, bounded charts, and cardinality heights}

\subsection{Exact completion of the stable choices}
\label{sec:stable-completion}
Let a finite digraph have an involution $\theta$ on vertices reversing
arcs. An individually fixed arc has the form $e:u\to\theta u$.
Let $D$ be an RC-invariant DAG from which all such candidate arcs
have been removed. Write $a_D(v)$ and $b_D(v)$ for its longest
incoming and outgoing path lengths and $L_D$ for its longest path.
Reachability below includes paths of length zero.

\begin{lemma}[At most one fixed arc on a path]
\label{lem:one-fixed-arc}
An RC-invariant DAG has no directed path containing two
individually fixed arcs.
\end{lemma}
\begin{proof}
If $e:u\to\theta u$ and $f:v\to\theta v$ occur in that order,
let $P\colon\theta u\leadsto v$ be the intervening path. Then
$e,P,f,\RC(P)$ is a nonempty closed directed walk, a contradiction.
The argument includes an empty $P$.
\end{proof}

\begin{theorem}[Stable completion by 2-SAT]
\label{thm:stable-completion}
For a subset $R$ of the removed fixed arcs, $D\cup R$ is acyclic
if and only if it satisfies the following prohibitions:
\begin{enumerate}
\item Do not restore $e:u\to\theta u$ if $D$ has a path
      $\theta u\leadsto u$.
\item Do not restore distinct $e:u\to\theta u$ and
      $f:v\to\theta v$ together if $D$ has a path
      $\theta u\leadsto v$.
\end{enumerate}
For every acyclic completion,
\begin{equation}
 L(D\cup R)=\max\{L_D,\ \max_{e:u\to\theta u\in R}(2a_D(u)+1)\}.
 \label{eq:stable-length}
\end{equation}
Thus, after fixing the nonstable PCR selections in an even-order
RC de Bruijn graph, existence of an MDS completion with $L\le\ell$
is decided by 2-SAT in polynomial time in the explicit graph size.
\end{theorem}
\begin{proof}
Each prohibition is necessary by closing one fixed arc or applying
\Cref{lem:one-fixed-arc}. Conversely a cycle must use a restored
arc. If it uses exactly one it violates the first prohibition;
otherwise two consecutive restored arcs on the cycle violate the
second. For the length formula, every path uses at most one such
arc. The longest prefix ending at $u$ and suffix starting at
$\theta u$ can be concatenated with it: any repeated vertex would
give a cycle. RC gives $b_D(\theta u)=a_D(u)$, proving equality.

For MDS completion delete the fixed nonstable selections and all
individually fixed arcs to form $D$. If $D$ is cyclic or $L_D>\ell$,
reject. Otherwise introduce a variable for restoring each fixed
arc, require exactly one per stable pair, and add the two types of
prohibition as unary and binary clauses. Also forbid any restored
arc with $2a_D(u)+1>\ell$. These are exactly the necessary and
sufficient constraints. Reachability and DAG distances are polynomial.
The implication graph decides 2-SAT by checking that no variable
and its negation belong to one strongly connected component.
\end{proof}
The implication-graph algorithm is classical
\cite{AspvallPlassTarjan1979}; the complete RC reachability and
length reductions are proved above. The algorithm fixes the
nonstable selections first; it is not a polynomial algorithm for
the global MDS optimization problem or for counting all 2-SAT models.
For $\ell=106$, a restored fixed arc must have $a_D(u)\le52$.

\begin{proposition}[The complete stable fibre of $M_{107}$]
\label{prop:stable-fibre}
Keeping all nonstable selections of the canonical $M_{107}$ fixed
leaves exactly 128 RC MDS: 121 of the 128 stable choices are forced
and seven are free. The resulting cube has ordinary-component
minimum profile
\[
 107:8,\qquad109:8,\qquad111:16,\qquad113:32,\qquad115:64.
\]
The 128 endpoints belong to distinct ordinary components. None of
these fixed-exterior completions has $L\le106$.
\end{proposition}
\begin{proof}[Exact certificates]
The stable-cube certificate reconstructs all fixed arcs, all
reachability prohibitions and all costs in \eqref{eq:stable-length}.
It verifies the 128 DAGs and, for each, a one-hit cycle one arc
longer than its length. These certify the component minima, not
just the fibre minima. Distinct stable assignments in this cube
are neither equal nor global complements, since 121 bits are
fixed. \Cref{lem:stable-pcr-parity} separates their components.
A 107-arc path using only nonstable PCRs remains after every stable
change, and independently obstructs the target 106.
\end{proof}

\subsubsection{Allowing one extra selected arc}
Let $N$ be the number of PCRs. At cost at most $N+1$, an RC
feedback set has exactly one selection in every nonstable PCR:
surplus there comes in RC pairs and costs at least two. At cost
$N+1$, exactly one stable PCR is double. Its selected pair is
either its two individually fixed arcs or a nonfixed RC pair.

\begin{corollary}[Complete fixed-exterior oracle for excess at most one]
\label{cor:excess-one-oracle}
For even $q,k$ and free alphabet complement, fix an RC selection
of one arc per nonstable PCR. Existence of an RC feedback set
extending it with cost at most $N+1$ and $L\le\ell$ is decided
by at most $1+\sum_{P\ \mathrm{stable}}|P|/2$ instances of 2-SAT.
This is polynomial in the explicit graph size. For DNA $k=8$
the number of branches is $1+128+366=495$.
\end{corollary}
\begin{proof}
The preceding classification is exhaustive because every PCR
must be hit. Take one branch with no exceptional PCR, or choose
the exceptional PCR and its double selection. A stable PCR of
period $p$ has one fixed pair and $(p-2)/2$ nonfixed pairs, giving
$p/2$ exceptional branches. Construct $D$ by deleting the fixed
nonstable selections, the chosen exceptional nonfixed pair if any,
and all individually fixed arcs. Reject cyclic or overlong $D$.
Ordinary stable pairs require exactly one restored fixed arc.
For the exceptional pair, force both restoration variables to zero
if both fixed arcs were selected, or both to one if a nonfixed
pair was selected. All constraints are 2-CNF.
\Cref{thm:stable-completion} applies to any subset of restored
fixed arcs, including these forced cases, and gives exact clauses.
Their union over the branches is precisely the desired family.
The stable PCRs have 988 arcs at DNA order eight, yielding 495.
\end{proof}
This corollary combines the completion theorem with the surplus
classification; it does not choose the 4051 nonstable RC-PCR
groups of the global problem. Its finite regression includes
satisfiable and unsatisfiable 2-SAT branches, not just cases
rejected before the SAT step.

\subsubsection{Rank projection and cuts with the correct surplus}
\begin{proposition}[Continuous ranks for Boolean endpoints]
\label{prop:boolean-ranks}
For a Boolean arc indicator $n$ and integer $\ell\ge0$, the residual
is a DAG with $L\le\ell$ if and only if there is a real rank
$r\in[0,\ell]^V$ such that
\[
 r(h(e))-r(t(e))\ge1-(\ell+1)n(e).
\]
If $n$ is RC invariant the rank may have mate sum $\ell$.
\end{proposition}
\begin{proof}
An integral longest-path rank proves necessity, including on
selected arcs where the right side is $-\ell$. Conversely summing
along zero arcs excludes cycles and paths longer than $\ell$.
Replace $r(v)$ by $(r(v)+\ell-r(\theta v))/2$ for the last claim.
\end{proof}
Integrality of the signed clock in \Cref{thm:bounded-chart} remains
essential; this proposition assumes Boolean $n$.

The rank system can be projected exactly to a boundary $B$ of
variable arcs, retaining every variable-arc inequality on its
boundary endpoints. Let $D$ be the fixed residual DAG and keep all
inequalities $r(v)-r(u)\ge d_D(u,v)$ for reachable boundary pairs,
where $d_D$ is the longest path distance. Also keep
$a_D(v)\le r(v)\le\ell-b_D(v)$ and check $L_D\le\ell$.
To extend feasible boundary values, set the rank of any vertex
$v$ to the maximum of $a_D(v)$ and all
$r(u)+d_D(u,v)$ with $u\in B$ reaching $v$.
The boundary values are preserved; the suffix bounds keep every
extended rank at most $\ell$, and all fixed arc inequalities hold.
This proves exact elimination. It may create many boundary-pair
constraints and is not an automatic reduction in total model size.

\begin{corollary}[Two-arm inequality with stable surplus]
\label{cor:surplus-two-arm}
Let a stable PCR $P$ have fixed arcs $e_i:u_i\to\theta u_i$,
$i=0,1$. For each $i$ choose a path of $h$ nonfixed arcs ending
at $u_i$, and let $U$ be the union of their arc sets. Every RC
feedback set $M$ with $L(M)\le2h$ satisfies
\[
 \sum_{e\in U}\ind_M(e)+\bigl(|M\cap P|-1\bigr)\ge1.
\]
\end{corollary}
\begin{proof}
The PCR is hit. If it is hit at least twice the inequality is
immediate. Otherwise RC forces its sole selected arc to be fixed,
so the other $e_i$ is residual. If $M$ avoided both arms, RC
would also leave both reflected arms residual. The arm ending
at $u_i$, followed by $e_i$ and its reflected arm, would be a
residual walk of $2h+1$ arcs. It is either an overlong path or
contains a cycle, both impossible.
\end{proof}
The sum uses the full arc universe, including arcs that become
selectable when surplus is allowed. The surplus belongs to the
\emph{stable} PCR $P$. At MDS cost it vanishes; at cost $N+1$
it can legitimately deactivate a clause. Omitting it is false:
for binary $k=4$, the RC feedback set
\[
 \{0000,0011,0100,0101,1000,1100,1101,1110,1111\}
\]
has $L=2$. The stable PCR $\{0011,0110,1001,1100\}$ is hit twice,
while neither one-arc arm $0001$ or $0110$ is selected. The
unlifted inequality would read $0\ge1$.

\subsection{A complete bounded chart of RC endpoints}
\label{sec:signed-chart}
Assume throughout this section that $q$ and $k\ge2$ are even,
the alphabet complement has no fixed letter, and a base indicator
$m$ is RC invariant with exactly one selection per PCR. Lower
vertices have odd length and occur in distinct pairs $\{u,\theta u\}$.
The base need not be acyclic for the algebraic representation below.

\begin{lemma}[Stable PCRs and a parity restriction]
\label{lem:stable-pcr-parity}
Every RC-stable PCR has exactly two individually RC-fixed arcs.
An RC selection of one arc in that PCR chooses one of them.
Every integral combination of paired transfers
\[
 g_{u,a}=\ind_{ua}-\ind_{au}
             +\ind_{\RC(ua)}-\ind_{\RC(au)}
\]
preserves the parity of each individually fixed arc coefficient.
If two RC MDS differ by an integral gradient, all their fixed-arc
bits are either unchanged or simultaneously complemented.
\end{lemma}
\begin{proof}
Write $\RC(w)=\rot^j w$ on an orbit of primitive period $p$.
The induced reflection of letter positions cannot fix a position,
since a letter is different from its complement. Thus $p$ is even
and $j$ is even. Fixed rotations solve $2i=j\pmod p$, giving two
solutions. A one-element RC-invariant selection must be fixed.
At a fixed arc the two summands in each RC pair in $g_{u,a}$
coincide, so its coefficient is even.
For $n-m=\nabla f$, comparison of mate arcs makes
$f(v)+f(\theta v)=C$ constant. On $e:u\to\theta u$,
$n(e)-m(e)=2f(u)-C\equiv C\pmod2$; Boolean endpoints prove the claim.
\end{proof}
For DNA $k=8$, the 128 stable choices, modulo simultaneous
complementation, yield a 127-bit ambient label for ordinary
components. This is neither a complete invariant nor a claim that
all labels are realized. Omitting independent stable corrections
therefore imposes a genuine restriction on an integral transfer search.

\begin{lemma}[Reconstruction from a signed cochain]
\label{lem:signed-reconstruction}
Let $x:E\to\Z$ be RC invariant and sum to one on every PCR.
If $T\ge1$ and an integral $H$ satisfy
\begin{equation}
 H(h(e))-H(t(e))+Tx(e)\ge1,\qquad
 H(v)+H(\theta v)=T-1,
 \label{eq:signed-clock}
\end{equation}
then
\[
 n(e)=x(e)-\floor{H(t(e))/T}+\floor{H(h(e))/T}
\]
is an RC MDS indicator and $L(n)\le T-1$.
\end{lemma}
\begin{proof}
Write $H=Ta+r$, $0\le r<T$. Then
$Tn(e)+r(h(e))-r(t(e))\ge1$, so integrality gives $n(e)\ge0$.
Its sum on each PCR is one by telescoping. Since the PCRs partition
the arcs, these conditions force $n(e)\in\{0,1\}$. Rank $r$
increases along each zero arc. The mate sum gives
$r(v)+r(\theta v)=T-1$ and $a(v)+a(\theta v)=0$, making
$n=x-\nabla a$ RC invariant. Its cardinality attains the PCR lower
bound. This includes $T=1$.
\end{proof}

Choose one representative of each lower-vertex pair and a reference
letter $a_*$. In each stable PCR $P$, let $f_P^0$ be the selected
fixed arc of $m$ and $f_P^1$ the other, and set
$\eta_P=\ind_{f_P^1}-\ind_{f_P^0}$. Put
\[
 x=m+\sum_{u,\,a\ne a_*}z_{u,a}g_{u,a}
                         +\sum_{P\ \mathrm{stable}}\gamma_P\eta_P.
\]
\begin{theorem}[Complete bounded endpoint chart]
\label{thm:bounded-chart}
An RC MDS of residual length at most $T-1$ exists if and only if
\eqref{eq:signed-clock} has a solution with
\[
 z_{u,a}\in\{-2,-1,0,1,2\},\quad \gamma_P\in\{0,1\},\quad
 -T\le H(v)\le2T-1,
\]
all coordinates integral. There is no restriction on the number
of nonzero sites $u$.
\end{theorem}
\begin{proof}
Each generator preserves RC and each PCR sum, so sufficiency is
\Cref{lem:signed-reconstruction}. For necessity, take a required
endpoint $n$. In one PCR of each nonstable RC pair, transport the
selection of $m$ to that of $n$ along a rotation path shorter than
a full turn, and add its RC companion. After canonicalizing $u$,
this gives transfer coefficients $t_{u,a}\in\{-1,0,1\}$: a
coordinate can arise only from a rotation step or its reversed RC
companion in the other PCR, and different PCR pairs cannot share it.
Treat stable PCRs directly with $\gamma_P\eta_P$.

The identities
\[
 g_{\theta u,\bar a}=-g_{u,a},\qquad
 \sum_a g_{u,a}=\nabla(\ind_u-\ind_{\theta u})
\]
allow elimination of the reference coordinate. Set $b_u=t_{u,a_*}$
and $z_{u,a}=t_{u,a}-b_u$. Then $n=x+\nabla f$, where
$f=\sum_u b_u(\ind_u-\ind_{\theta u})$ takes values in
$\{-1,0,1\}$ and is antisymmetric. Thus $|z_{u,a}|\le2$.
The bounded autodual-rank proof in \Cref{lem:autodual-rank} applies
also here at $k=2$: take an integral rank $r\in[0,T-1]$ for the
residual of $n$, with mate sum $T-1$. Setting $H=r-Tf$ gives the
stated bounds and all inequalities.
\end{proof}
At DNA order eight the chart uses $8192\cdot3=24576$ transfer
coordinates, 128 stable bits and 8192 independent clock coordinates,
for 32,896 integer variables. A signed $x$ need not be Boolean or
acyclic. The theorem concerns its reconstructed endpoint, not the
legality of intermediate local moves. The three-site exclusion below
allows arbitrary integer coefficients on those sites and arbitrary
retiming; its local scope is not a limitation of this complete chart.

\subsection{Bounded heights and cardinality above the PCR minimum}
\label{sec:height-excess}
The MDS objective fixes cardinality first. A complementary question fixes
the path bound and minimizes cardinality. Write
\[
 \tau_{\RC}(\ell)=\min\{|M|:M\text{ is an RC feedback set and }L(M)\le\ell\}.
\]
For DNA $k=8$, every such set has at least 8230 arcs. A set of
8232 arcs is not an MDS, even when it is inclusion-minimal.

\begin{theorem}[Exact antisymmetric height formulation]
\label{thm:height-formulation}
Let $G$ be a finite digraph with a vertex involution $\theta$ reversing
arcs, and let $H\ge0$ be an integer. The minimum cardinality of an
RC feedback set with residual length at most $2H$ is
\[
 \min_{\substack{h:V\to\Z,\ |h(v)|\le H\\h(\theta v)=-h(v)}}
       |\{e:u\to v:h(v)\le h(u)\}|.
\]
The statement allows fixed vertices of $\theta$.
\end{theorem}
\begin{proof}
For a feasible height $h$, retain only strictly increasing arcs.
This is an RC DAG of path length at most $2H$, proving one
inequality. Conversely take a feasible feedback set and its
residual longest incoming rank $d$. The half-integral height
$c(v)=(d(v)-d(\theta v))/2$ lies in $[-H,H]$, is antisymmetric,
and increases by at least one on residual arcs. Round nonintegral
values away from zero, keeping integers fixed. For endpoints on
one side of zero their rounding increments agree if both are
half-integral; across zero the gap grows. With exactly one
half-integral endpoint an integral lower gap bound of one means
the original gap is at least $3/2$, so losing at most $1/2$
is harmless. Thus the resulting integral $h$ still increases
on all residual arcs. It stays in $[-H,H]$ and is zero on fixed
vertices. Its nonincreasing arcs form a subset of the given
feedback set, proving the reverse inequality.
\end{proof}
Without antisymmetry, maximizing the increasing arcs is the
classical Max-$k$-Ordering formulation, here with $2H+1$ labels
\cite{KenkreEtAl2015}. The statement above supplies the exact
RC restriction for an even path bound, with a proof rather than
a continuous-relaxation assumption.

\begin{proposition}[Cost 8232 at length 105]
\label{prop:8232}
There is an RC feedback set $S$ with $|S|=8232$ and $L(S)=105$.
It is inclusion-minimal even among feedback sets without RC.
It hits 8228 PCRs once and two nonstable companion PCRs twice.
In particular
\[
 8230\le\tau_{\RC}(106)\le8232.
\]
The same upper bound holds for $\tau_{\RC}(105)$.
\end{proposition}
\begin{proof}[Exact certificates]
The word list \pathfile{r11/certificates/S8232.words.txt}, height
certificate, rank and attaining path verify the first two numbers.
The checker reconstructs the PCR partition and the stated
multiplicities. For each singly hit PCR, its rotation cycle
certifies necessity of its selected arc. For the four selected
arcs in the double PCRs, four explicitly stored one-hit cycles
of lengths six or nine provide the missing necessity witnesses.
Removing any selected arc therefore restores a directed cycle.
The PCR count proves the lower bound 8230 independently of this
construction. Neither inclusion-minimality nor these short cycles
prove that 8232 is a minimum at the required length.
\end{proof}

There are two further cost-8232 witnesses $S_A,S_B$ of length 105
in \pathfile{r13/certificates/}. They arise by adding the RC pair
$\{\texttt{GAAAAAAA},\texttt{TTTTTTTC}\}$ to the two length-107
MDS \pathfile{M107_panel_02.words.txt} and
\pathfile{M107_panel_03.words.txt}. Those MDS are in one ordinary
component and opposite sectors. In this component, two is the
minimum number of RC additions needed to reach length at most 106:
the supplied simple 108-cycle has one selected arc and no
individually fixed arcs. Any single RC addition would have to be
fixed, so it cannot repair that cycle. Gradients preserve its
intersection count. The two displayed additions attain length 105.
For the original canonical $M_{107}$, a separate exact census
instead gives minimum RC augmentation cost four. These are
fixed-base or fixed-component augmentation statements, not
global cardinality lower bounds.

Adding either word of the displayed pair alone gives a set of
8231 arcs with $L=106$, but that set is not RC invariant. This
separates an ordinary construction from the still-open RC target.

\begin{proposition}[Affine pruning is exhausted for three bases]
\label{prop:affine-pruning}
For each of $S,S_A,S_B$, no smaller Boolean RC feedback indicator
of the form
\[
 n=\ind_S-a+\nabla f,\qquad
 a:E\to\Z_{\ge0},\quad a\ne0,\quad a\text{ RC invariant},
 \quad f:V\to\R,
\]
has residual length at most 106 (replace $S$ by the chosen base).
For the first base no smaller feedback endpoint of this form
exists at any length. For $S_A,S_B$ the smallest attainable
length in this family is 107.
\end{proposition}
\begin{proof}[Reduction and exact cycle certificates]
On each PCR, gradients telescope and a feedback indicator has
positive integral sum. Hence $a$ vanishes on every singly hit
PCR, including the stable ones. Each base has just one doubled
nonstable PCR pair. In each of its two PCRs, $a$ has sum at most
one. RC and $a\ne0$ force the sums to be one, so $a$ is one
RC pair of arcs chosen from this orbit pair. There are exactly
eight possibilities, including arcs not selected in the base.
The whole de Bruijn graph is balanced, so $\sum_e\nabla f(e)=0$;
any endpoint then has cardinality 8230.

For the first base all eight choices have a certified closed
walk of nonpositive $\ind_S-a$ weight. Its weight cannot change
under a gradient; a Boolean feedback indicator must have positive
weight on every nonempty closed walk. For each of the other two
bases there is one negative and six zero-weight obstructions.
The final case has a 108-cycle of weight one, forcing $L\ge107$.
In that case subtracting the pair actually gives the corresponding
length-107 MDS, so the bound is attained. All 24 walks and their
integer weights are checked in
\pathfile{r13/certificates/affine_pruning.json}.
\end{proof}
Allowing real $f$ does not weaken the cycle obstructions. Between
Boolean endpoints an integral gradient also has an integral
potential after a constant normalization, by propagation along
the connected graph. This exhaustion concerns subtraction and
retiming. It does not allow arbitrary new inserted arcs, which
are a separate research direction.

\section{Balanced loads and finite-pool closure}

\subsection{Balanced closed-walk loads and the exact closure of a finite pool}
\label{sec:balanced-loads}
The complete endpoint charts above retain Boolean and acyclicity constraints.
We now isolate a weaker necessary test: nonnegative combinations of a fixed
pool of closed-walk inequalities whose exterior incidence is invariant under
real gradients. This test has an exact finite linear-programming description.
Its scope is a real-gradient class on the nonstable arcs, rather than an
ordinary complete-move component on the full graph.

Let $k\ge2$ be even and let the alphabet have a fixed-point-free complement.
In $G=B(q,k-1)$ write $S$ for the union of RC-stable PCRs,
$E_0=E\setminus S$, and $N_S$ for their number. Fix an integer $T\ge k$.
For $b\ge0$ define the aggregate stable budget
\[
 \mathcal B_b=\{c\in\R^{N_S}:c_P\ge1,\ \sum_Pc_P\le N_S+b\}.
\]
This relaxation has no upper bounds $c_P\le|P|$, Boolean constraints or
acyclicity requirement. All projections below refer to this stated budget.
For an exterior $y:E_0\to\R$, its real-gradient class is
$y+\nabla f|_{E_0}$ with $f:V\to\R$ and
$\nabla f(e)=f(\tail e)-f(\head e)$, as in \Cref{sec:base}.

\begin{lemma}[Closed-walk counting inequality]\label{lem:walk-budget}
If $M$ is an RC feedback set with $L(M)\le T-1$ and $n=\ind_M$,
then every nonempty closed walk $W$, with multiplicity vector $\chi_W$, satisfies
\begin{equation}
 \langle\chi_W,n\rangle\ge\ceil{|W|/T}.\label{eq:walk-budget}
\end{equation}
\end{lemma}
\begin{proof}
The walk meets $M$, since a nonempty residual closed walk contains a cycle.
Cut its circular sequence at the selected occurrences. Each piece has one
selected arc followed by at most $T-1$ residual arcs: a residual stretch
cannot repeat a vertex and is bounded by $L(M)$. Thus $r$ selected
occurrences give $|W|\le Tr$. Repetitions are counted with multiplicity.
\end{proof}

\begin{proposition}[Stable-load criterion and aggregate normal form]
\label{prop:balanced-normal-form}
The stable subgraph consists of vertex-disjoint directed PCR cycles.
Let $F=\sum_j\lambda_j\chi_{W_j}$ with $\lambda_j\ge0$, and put $A=F|_{E_0}$.
Then $A(\nabla f)=0$ for every real potential $f$ if and only if $F$ has a
constant load $m_P$ on the arcs of each stable PCR $P$.
For such a combination set
\[
 K=\sum_j\lambda_j\ceil{|W_j|/T},\qquad M_* =\max_Pm_P.
\]
Its exact aggregate projection is
\begin{equation}
 A(y)\ge K-\sum_Pm_P-bM_* .\label{eq:balanced-projection}
\end{equation}
If $M_*>0$, adjoining nonnegative weighted stable PCR cycles makes all
positive stable loads equal to $M_*$ without changing this projected
inequality. Rational weights remain rational and can be cleared to integers.
\end{proposition}
\begin{proof}
A word in a stable PCR has equal counts in every complementary letter pair,
because RC is a rotation of that word. A fixed $(k-1)$-letter prefix can be
completed to balanced counts by at most one letter: distinct letters add
distinct signed unit vectors to its imbalance. The same argument applies to
suffixes. Hence each vertex has stable indegree and outdegree at most one;
rotation closure gives vertex-disjoint cycles. This argument uses necessity
of balanced counts, not a converse characterization of RC stability.

An arc vector annihilates all gradients exactly when its divergence is zero,
as testing the potentials supported at individual vertices shows. The full
vector $F$ is a circulation. Thus $A$ is a circulation exactly when $F|_S$
is one; on the disjoint stable cycles this means constant loads.
Summing \eqref{eq:walk-budget} yields
$A(n|_{E_0})+\sum_Pm_Pc_P\ge K$. Over $\mathcal B_b$ the maximum stable
term is $\sum_Pm_P+bM_*$: place all excess on a largest-load coordinate.
This proves the exact projection of this single combined row and the budget;
it is not a simultaneous projection of all original walk rows.

For $U=\{P:m_P>0\}$ adjoin weight $M_*-m_P$ of the PCR cycle $P$.
Its length is at most $k\le T$, so its counting right side is one.
The new right side is $K'=K+\sum_{P\in U}(M_*-m_P)$ and its stable maximum
is $M_*(|U|+b)$; subtraction gives precisely \eqref{eq:balanced-projection}.
If every load vanishes no normalization is needed. Clearing denominators
proves the last assertion.
\end{proof}
The circulation and normalization argument works on any finite graph whose
distinguished subgraph is a union of vertex-disjoint cycles of length at most
$T$. The RC de Bruijn geometry supplies this hypothesis.

\begin{theorem}[Exact finite-pool closure]\label{thm:finite-pool-closure}
Fix a finite pool of mixed closed walks $W_1,\ldots,W_J$, each containing a
stable arc. Write $s_{ej}=\chi_{W_j}(e)$ for $e\in S$,
$A_j(y)=\sum_{e\in E_0}\chi_{W_j}(e)y_e$ and $d_j=\ceil{|W_j|/T}$.
Let $F_*(y)$ be the maximum of
\begin{equation}
 \sum_j\lambda_j(d_j-A_j(y))-\sum_Pm_P\label{eq:pool-primal}
\end{equation}
subject to $\lambda_j\ge0$, $0\le m_P\le1$ and
$\sum_js_{ej}\lambda_j=m_P$ for every $e\in P$, every stable $P$.
For every $b\ge0$, the following are equivalent:
\begin{enumerate}
\item No nonnegative combination from this pool with gradient-invariant
exterior incidence excludes $y$ by \eqref{eq:balanced-projection}.
\item $F_*(y)\le b$.
\item There are signed real coefficients $\gamma_e$, $e\in S$, such that
\begin{align}
 A_j(y)+\sum_{e\in S}s_{ej}\gamma_e&\ge d_j &&(1\le j\le J),\label{eq:pool-extension}\\
 \Gamma_P:=\sum_{e\in P}\gamma_e&\ge1 &&(P\text{ stable}),\notag\\
 \sum_{e\in S}\gamma_e&\le N_S+b.\notag
\end{align}
\end{enumerate}
If $y$ is RC invariant and the pool is RC closed, the lift $\gamma$ can be
required to be RC invariant. Individual lift coordinates have no sign,
integrality, Boolean or upper-bound restrictions.
\end{theorem}
\begin{proof}
The primal is nonempty because zero is feasible. Every $\lambda_j\le1$:
choose a stable arc in $W_j$, whose positive integer multiplicity contributes
to a total load at most one. Thus the feasible set is compact and the maximum
is finite and attained. Its equalities impose exactly the circulation
criterion of \Cref{prop:balanced-normal-form}.

A feasible objective larger than $b$ is larger than $b\max_Pm_P$ because
$b\ge0$ and $m_P\le1$, and hence separates $y$. Conversely a separating
combination has $M_*>0$: in a mixed pool, a nonzero nonnegative combination
cannot have all stable loads zero. Divide its weights and loads by $M_*$.
The normalized feasible primal point has objective larger than $b$.
This proves the first equivalence.

We explicitly derive the dual, using classical finite LP strong duality
\cite[Chapter 5]{BoydVandenberghe2004}. Put free multipliers $\gamma_e$ on
$m_P-\sum_js_{ej}\lambda_j=0$ and nonnegative $t_P$ on $m_P\le1$.
The Lagrangian is
\[
 \sum_Pt_P+\sum_j\lambda_j\left[d_j-A_j(y)-\sum_es_{ej}\gamma_e\right]
 +\sum_Pm_P[-1+\Gamma_P-t_P].
\]
Its supremum over nonnegative $\lambda,m$ is finite precisely when
\[
 \sum_es_{ej}\gamma_e\ge d_j-A_j(y),\qquad
 t_P\ge\Gamma_P-1,\quad t_P\ge0.
\]
The dual objective is $\sum_Pt_P$, and a feasible primal of finite value has
an attaining dual of equal value.

Formally add every stable PCR cycle as a column. This leaves the primal
maximum unchanged. If its coefficient is $\eta_P$, remove it and replace
$m_P$ by $m_P-\eta_P$; the remaining loads are nonnegative and at most one,
and both right-side contribution and subtracted mass drop by $\eta_P$.
Conversely add zero coefficients. These columns impose $\Gamma_P\ge1$ in
the dual because their right sides are one. Its minimum is at most $b$
exactly when $\Gamma_P\ge1$ and $\sum_P\Gamma_P\le N_S+b$, taking
$t_P=\Gamma_P-1$ for sufficiency. This is \eqref{eq:pool-extension}.
Finally RC permutes the mixed rows and preserves each stable PCR set.
Averaging $\gamma$ with $\gamma\circ\theta$ preserves feasibility and budget.
\end{proof}

The convention can also be checked directly. If an endpoint satisfies
$n|_{E_0}=y+\nabla f|_{E_0}$, take
$\gamma=n|_S-\nabla f|_S$. The full cochain $y+\gamma=n-\nabla f$
has the same closed-walk and PCR evaluations as $n$. It satisfies the
extension whenever the endpoint satisfies its stable budget. Data using
$\delta f= f(\head e)-f(\tail e)$ require $\delta=-\nabla$;
transport $y=x+\delta a$ then transports the lift by
$\gamma_y=\gamma_x+\delta a=\gamma_x-\nabla a$.

\begin{corollary}[The MDS budget]\label{cor:mds-pool}
At $b=0$, \eqref{eq:pool-extension} forces $\Gamma_P=1$ on every stable PCR.
Every balanced row reduces to $A(y)\ge K-\sum_Pm_P$.
\end{corollary}
\begin{proof}
Each of the $N_S$ masses is at least one and their total is at most $N_S$.
Substitute $c_P=1$ in the combined row.
\end{proof}
This specialization remains a necessary test on the exterior. Pure $E_0$
walks must be checked separately, and feasibility of a signed lift does not
imply a Boolean stable completion, a clock or a full endpoint. Adding mixed
walks can strictly strengthen the test, as the following single example shows.

\begin{proposition}[An exterior passing one pool and excluded by new returns]
\label{prop:core-pool-strictness}
There is an RC exterior $Y$ of 8102 nonstable DNA8 arcs, one per nonstable PCR,
whose residual core $(V,E_0\setminus Y)$ is a DAG of length exactly 106.
At $T=107$ a specified pool of 1804 mixed walks admits an RC signed rational
lift of total stable mass 128 for $y=\ind_Y$. Thus this entire balanced-pool
closure passes at both $b=0$ and $b=1$. Nevertheless every RC feedback set
$M$ with $L(M)\le106$ and
\[
 \ind_M|_{E_0}=\ind_Y+\nabla f|_{E_0},\qquad f:V\to\R,
\]
has $|M|\ge8235$. Attainment of 8235 in this class is not asserted.
\end{proposition}
\begin{proof}[Finite certificate reduction]
Encode $A,C,G,T$ by $0,1,2,3$. A length-eight word has ID $e<65536$,
tail $\floor{e/4}$ and head $e\bmod16384$; RC reverses the digits and
replaces $d$ by $3-d$. Rotation partitions the arcs into 8230 PCRs.
Exactly 128 PCRs are stable, containing 988 arcs. The other 8102 PCRs
form 4051 RC pairs.

All paths in this proof are relative to \pathfile{evidence/balanced_loads/}.
The literal witness and exact payload are
\pathfile{results/joint_core106.words.txt} and
\pathfile{results/joint_core106.json.gz}.
The companion verifier \pathfile{verify_case.py}
uses the declared shared exact kernel to reconstruct the carrier and check
all selections, RC, nonstable PCR counts,
and a rank equal to the longest incoming core distance. Every residual core
arc increases this rank, whose maximum is 106; a listed 106-arc residual
path proves equality. The core omits every stable arc freely and is not a
complete feedback-set witness.

The mixed pool is reconstructed from the literal sources and declared
alphabet images, joined walks and their RC images, deduplicating by arc
multiplicity. Its 1804 walks compress to 902 mixed rows on 622 stable RC
arc orbits. The exported rational lift has denominators one or two.
Exact row evaluation checks all mixed lowers, each of the 128 PCR masses
$\Gamma_P=1$, and total mass 128. By \Cref{thm:finite-pool-closure}, no
balanced combination of this pool and the stable PCR cycles separates $Y$.

For the stronger bound, forty further walks supply a return $Q_e$ entirely
in $E_0$ from $\head e$ to $\tail e$ for every arc $e$ of five stable PCRs.
Each $eQ_e$ is closed. Put
\[
 K_P=\sum_{e\in P}\ceil{(1+|Q_e|)/107},\qquad
 A_P(z)=\sum_{e\in P}\sum_{a\in Q_e}z(a).
\]
Their stable restriction is the incidence of the PCR cycle, so their external
incidence is a circulation. Hence $A_P(\nabla f)=0$ and
\eqref{eq:walk-budget} gives $c_P\ge K_P-A_P(\ind_Y)$.
The checked closed-walk lengths range from 53 to 111, with the following values:
\begin{center}
\begin{tabular}{lrrr}\toprule
PCR representative & $K_P$ & $A_P(\ind_Y)$ & lower on $c_P$\\\midrule
\texttt{ATCCCGGG} & 10 & 8 & 2\\
\texttt{ATCGCGCG} & 9 & 7 & 2\\
\texttt{CCCGGGCG} & 9 & 7 & 2\\
\texttt{CCGCGCGG} & 9 & 7 & 2\\
\texttt{CCGCGGCG} & 9 & 7 & 2\\\bottomrule
\end{tabular}
\end{center}
The verifier checks adjacency, closure, $E_0$ support, complete PCR coverage,
ceilings, multiplicities, circulation and evaluation. The remaining 123
stable PCRs require one hit each, so stable cost is at least 133.
A gradient telescopes on each nonstable PCR, preserving its selected count
one. Nonstable cost is therefore 8102, proving $|M|\ge8102+133=8235$ for
arbitrary real $f$.
\end{proof}

Summing the five return rows gives $A(y)+\sum_{P\in U}c_P\ge46$.
For an RC endpoint of cost at most 8231, nonstable surplus is even and must
vanish. Its stable budget is at most 129; after the other 123 mandatory hits,
$\sum_{P\in U}c_P\le6$. Thus $A(y)\ge40$, or $A(y)\ge41$ in the MDS branch.
On $Y$ the value is 36. These are weighted occurrence thresholds, not counts
of distinct newly selected words. The example proves strictness relative to
the stated pool, without asserting independence from every retained historical
row. It leaves $8230\le\tau_{\RC}(106)\le8232$ unchanged and gives no global
lower bound or attained optimum in the new real-gradient class.

\section{Main arithmetic results}
\label{sec:arithmetic-interface}
The arithmetic theory explains which positional cancellations can occur before one asks whether they change a terminal or its component. Its complete proofs, including all ancillary structural and orbit counts, are in the technical supplement, \Cref{sec:components,sec:twice-prime-structural,sec:dna-certificates,sec:rational-classification,sec:complexity,ext:sec:blocks}.

For even $k\ge4$ with $t$ distinct odd prime divisors, the accidental DNA embedding spectrum in $\mathcal W$ is exactly
\[
 \E_t=\left\{\frac{v+u}{v-u}:0<u<v\le2^t,\ (u,v)=1\right\}.
\]
This is \Cref{ext:thm:farey}: prime-power splitting and the rational tensor kernel reduce necessity to a bounded mixed difference, and the signed-one-hot realization supplies actual labelled words for sufficiency. The result depends on the number of distinct odd primes, not their values or multiplicities. It is an embedding spectrum, not a terminal-wall classification.

A real algebraic ratio $\rho>1$ has an accidental positional DNA embedding at some even order if and only if it belongs to a cyclotomic field (\Cref{ext:thm:algebraic}). The constructive sufficiency allows the order to grow. Field membership at a prescribed order is only a necessary gate (\Cref{thm:component-field,cor:dna-field-gate}); minimal realizing orders and active algebraic midpoint realization remain open.

At twice-prime orders the structural formula and rational lower-resonance classification are \Cref{thm:twice-prime-structural,thm:rational-twice-prime}. Exact certificate transport, the two-odd-prime counts, rational seed and midpoint classifications, and direct-membership bit complexity are retained in \Cref{thm:dna-certificate,thm:galois-certificate,ext:thm:count,ext:thm:seed,ext:thm:mid,thm:membership-complexity}. The proofs keep the positional alphabet restrictions separate from unrestricted root-of-unity relations. The residual three-block interface in \Cref{ext:thm:paths} connects this arithmetic to the wall geometry of Section 4.

\section{Limits, open questions, and evidence availability}
\label{sec:boundaries}
The all-order rational embedding spectrum, rational twice-prime
classifications, complete fixed-labelled-$\mathcal W$ selector $k=8$ atlas, ordinary
component optimization and existence of exactly two RC sectors
are established, together with sharp fixed-sector cost, a complete
bounded chart, conditional stable completion and exact balanced finite-pool
closure. The latter remains a relaxation with signed real lifts. The following
questions remain.

\begin{enumerate}
\item \textbf{Global DNA optimum at $k=8$.}
The construction has $L=107$, and 107 is its exact component
optimum. The minimum over all RC MDS is unknown.
Any $L\le106$ construction must leave that component and hit the
displayed 108-cycle at least twice. This necessary condition
is not a sufficient construction or a global lower bound of 107.
The 128-member stable fibre and the three-site chart domain are
already closed at this target. Searching those same domains again
cannot improve the result.

\item \textbf{Exact cardinality at path bound 106.}
We have $8230\le\tau_{\RC}(106)\le8232$, with cost 8232 already
attaining length 105. Cost 8231 would require exactly one double
stable PCR; the 495-branch completion theorem solves its stable
subproblem only after the nonstable choices are fixed. The eight
regional exclusions and three affine-pruning exhaustions are not
global exclusions. The real-gradient-class lower in
\Cref{prop:core-pool-strictness} is likewise local to its stated affine class.
A new insertion or a change of nonstable component may escape these domains.

\item \textbf{Uniform changes of component.}
The four patches are certified at $k=8$. No theorem supplies
analogous improvements at arbitrary even order, jointly
preserving Boolean membership, RC, PCR counts and acyclicity.

\item \textbf{Fixed-order algebraic realization and active branches.}
The cyclotomic-field condition is sufficient when the order
may grow. At a prescribed order the full positional image,
minimal realizing order and efficient conductor bounds remain
unclassified. Eventual raw midpoint witnesses can have lambda
zero; general algebraic active midpoint realization is open.
The resolved quadratic power-of-two slice is not the full
higher-order domain.

\item \textbf{Higher-order terminal and component arrangements.}
At $k=8$, 86 fixed linear signs determine the terminal and ten
determine its encountered component, both minimally. General
orders and higher-dimensional weight spaces lack such a minimal
classification here. Adaptive or nonlinear encodings are distinct
questions. Other labelled sign/order assignments already at $k=8$ are outside $\mathcal W$ and their terminal and component arrangements are not classified here; no exclusion of all such weight maps follows from the 21-component atlas.

\item \textbf{Length control at mixed walls.}
Regular walls have width at most two. The mixed-wall indicator
formula does not imply a comparable uniform path-length bound;
a width-20 example is certified. The max-plus formula is exact,
but equality in $L\le2L_P+L_N+2$ is verified only in the finite
atlas and still needs a uniform alignment argument.

\item \textbf{Simultaneous cost in both RC sectors.}
Each sector optimum is $\ceil R-1$ or $\ceil R$.
The extra unit is now attained in one sector, while the other
sector in that example attains the ordinary optimum. Whether
both sectors of some ordinary component require the extra unit
remains unresolved here. All 42 sectors from the fixed-labelled-$\mathcal W$ atlas
still attain their ordinary optima.

\item \textbf{Component range and qualified symmetries.}
The minimum does not determine the maximum in a component or
settle the component-range questions of
\cite{MarcaisDeBlasioKingsford2024}. Naive Galois descent to
terminals is false. A useful restricted transport theorem must
explicitly preserve positivity, positional data and ties.
\end{enumerate}

None of these questions is an unproved premise of the established
results. Biological and software benefits require comparative
benchmarks. Odd-order constrained decycling and packing identities
are separate problems. The general height theorem permits fixed
vertices, but this does not remove the even-order hypotheses of
the PCR chart, paired-sector and stable-completion applications.

\subsection{Code and data availability}
The accompanying companion has repository home
\begin{center}\small
\url{https://github.com/aconsciousfractal/FCIG-Cyclotomic-Weight-Chambers-for-RC-Invariant-MDS}
\end{center}
This manuscript accompanies version 3.2.0. Its distributed evidence is identified by the immutable SHA-256 digest
\begin{center}\small\texttt{\EvidenceDigest}\end{center}
The companion documents the digest's scope and replay procedure. Paths abbreviated as \pathfile{rN/...} in this article are relative to \pathfile{evidence/advances/} at that repository; \pathfile{evidence/finite_assurance/} contains the original regression capsule. Literal witnesses, ranks, paths, cycles and rational certificates support the finite statements. Computation does not replace the uniform proofs, certify global optimality, or establish biological performance. This version identifier and digest do not assert an existing tag, release, DOI or journal publication.

\subsection*{AI assistance and responsibility}
AI systems assisted proof exploration, counterexample search, implementation of exact checks, drafting and editorial revision. The author is responsible for the mathematical claims and the artifact. Separate implementations provide computational cross-checks; their AI-assisted origin is not a claim of independent human peer review or formal proof verification. No complete historical model/version inventory is asserted.

\appendix
\section{Technical supplement: arithmetic proofs and exact counts}

\subsection{Component fields, structural zeros, and algebraic designs}
\label{sec:components}

A zero of a selector form is called \emph{structural} when it holds
componentwise, and therefore for every choice of positive magnitudes.  A zero
that is not structural is called \emph{accidental}.  This terminology refers
to the weight parameter, not to numerical error.

\begin{theorem}[Component-field zero criterion and structural extremality]
\label{thm:component-field}
Fix an even $k\ge4$.
\begin{enumerate}
  \item If $\beta_1,\ldots,\beta_m$ are linearly independent over $K_k$, then
  \[
    P_s(w)=0 \quad\Longleftrightarrow\quad X_i(w)=0\ \text{for every }i.
  \]
  \item If $\beta_1,\ldots,\beta_m$ are linearly independent over $K_k^+$,
  then
  \[
    \lambda_s(u)=0 \quad\Longleftrightarrow\quad L_i(u)=0\ \text{for every }i.
  \]
  \item For arbitrary admissible magnitudes, every componentwise zero remains
  zero.  Hence a field-generic table attains the universal structural floor
  for each of these two zero sectors.
\end{enumerate}
\end{theorem}

\begin{proof}
The decompositions~\eqref{eq:component-decomp} are linear relations in the
declared coefficient fields.  Under the corresponding field-linear
independence, the relation can vanish only when every coefficient vanishes.
The converse is immediate.  Componentwise vanishing does not involve the
$\beta_i$, so those states remain zero for every admissible table.  Every
other zero is an additional cancellation, proving the extremal assertion.
\end{proof}

The lower statement would be false as written without dividing out the
common factor $\sin(2\pi/k)$.  For example, at $k=6$ that sine is
$\sqrt3/2$; treating it as a rational coefficient confuses the coefficient
field with a common nonzero scalar.

\begin{corollary}[DNA field gate]
\label{cor:dna-field-gate}
For DNA magnitudes $(\rho,1)$, an accidental embedding zero forces
$\rho\in K_k$, and an accidental lower zero forces $\rho\in K_k^+$.
Field membership is necessary, not sufficient, for a realized DNA
cancellation.
\end{corollary}

\begin{proof}
An embedding relation has the form $\rho X_H+X_L=0$.  If it is accidental,
$X_H\ne0$ and $\rho=-X_L/X_H\in K_k$.  The lower proof is identical with
$L_H,L_L\in K_k^+$.  Membership alone supplies no labelled word whose two
component coefficients realize the required quotient.
\end{proof}

The gate gives exact schedules for probing or avoiding algebraic resonance.
We record three useful regimes.  All field-theoretic implications below are
standard consequences of conductor and ramification theory for cyclotomic
fields~\cite{Washington1997}.

\begin{corollary}[Three exact weight-design regimes]
\label{cor:weight-designs}
Let $\rho>1$ be the high DNA magnitude.
\begin{enumerate}
  \item Put $\varphi=(1+\sqrt5)/2$ and
  $\rho_{\mathrm{gold}}=\varphi^4=(7+3\sqrt5)/2$.  Then
  $\rho_{\mathrm{gold}}\in K_k$ exactly when $5\mid k$.  Thus the family is
  a conductor-five resonance probe.
  \item If $\rho$ generates a non-Galois real extension of $\Q$, then
  $\rho\notin K_k$ for every $k$.  In particular $\rho=\sqrt[3]{2}$ gives a
  uniform all-order structural-only design for the two sectors of
  \Cref{thm:component-field}.
  \item Given a finite horizon $K$, choose a prime $\ell>K$ with
  $\ell\equiv1\pmod4$ and put $\rho=\sqrt\ell$.  Then
  $\rho\notin K_k$ for every $4\le k\le K$, so the same two sectors are
  structural-only throughout the declared horizon.
\end{enumerate}
\end{corollary}

\begin{proof}
The quadratic field $\Q(\sqrt5)$ has conductor $5$, which gives the first
equivalence.  Every subfield of the abelian extension $K_k/\Q$ is Galois over
$\Q$; a non-Galois real field therefore cannot be contained in $K_k$.  For
the last statement, the prime $\ell$ ramifies in $\Q(\sqrt\ell)$, whereas all
finite ramification in $K_k$ is supported on primes dividing $k$.
\end{proof}

These regimes do not assert that the golden family resonates whenever
$5\mid k$.  They separate where resonance is algebraically impossible from
where a certificate-level realization must still be proved.

\begin{corollary}[Uniform radical magnitude family]
\label{cor:uniform-radical}
Fix $m\ge1$, choose an odd prime $d\ge\max\{m,3\}$, put
$\alpha=2^{1/d}$, and define
\begin{equation}
  \beta_i=\alpha^{i-1},\qquad 1\le i\le m.                              \label{eq:uniform-radical}
\end{equation}
Then the magnitudes are positive and distinct, and they are linearly
independent over $K_k$ for every $k$.  Consequently, at every even
$k\ge4$, the embedding and lower-lambda zero sectors contain only their
componentwise structural zeros.
\end{corollary}

\begin{proof}
The polynomial $x^d-2$ is Eisenstein at $2$, so
$E=\Q(\alpha)$ has prime degree $d$.  For any cyclotomic field $K_k$, the
intersection $E\cap K_k$ therefore has degree either $1$ or $d$ over $\Q$.
The second case would embed $E$ as an intermediate field of the abelian
Galois extension $K_k/\Q$, forcing $E/\Q$ to be Galois.  This is impossible:
$E\subset\R$, whereas the irreducible polynomial $x^d-2$ has nonreal roots
$\alpha\zeta_d^j$ and does not split in $E$.

Thus $E\cap K_k=\Q$.  Since $K_k/\Q$ is Galois, the two fields are linearly
disjoint, and the degree of $\alpha$ over $K_k$ remains $d$.  No nonzero
polynomial over $K_k$ of degree below $d$ can vanish at $\alpha$; because
$m\le d$, the powers $1,\alpha,\ldots,\alpha^{m-1}$ are independent over
$K_k$.  The conclusion follows from \Cref{thm:component-field}, with
independence over $K_k$ also implying independence over $K_k^+$.
\end{proof}

This family is an exact existence design.  It makes no claim about numerical
conditioning, magnitude range, downstream path quality, or practical
superiority to a DNA weight table.

\subsection{The twice-prime structural formula}
\label{sec:twice-prime-structural}

Let $k=2p$ with $p$ an odd prime and put $h=(p-1)/2$.  Identify the letters
with the vertices
\[
  V_m=\{\pm e_1,\ldots,\pm e_m\}\subset\Z^m
\]
through the component map $x\mapsto(\varepsilon_1(x),\ldots,
\varepsilon_m(x))$.

\begin{lemma}[Prime sine basis]
\label{lem:prime-sines}
The positive numbers
\[
  \sin(\pi/p),\ldots,\sin(h\pi/p)
\]
are linearly independent over $\Q$.
\end{lemma}

\begin{proof}
Suppose $\sum_{r=1}^h c_r\sin(r\pi/p)=0$ with $c_r\in\Q$, clear
denominators, and write $\xi=e^{\pi i/p}$.  Then
\[
  g(x)=\sum_{r=1}^h c_r(x^{h+r}-x^{h-r})
\]
satisfies $g(\xi)=0$ and has degree at most $p-1$.  The minimal polynomial
$\Phi_{2p}(x)=x^{p-1}-x^{p-2}+\cdots-x+1$ also has degree $p-1$.  Therefore
$g$ is zero or a scalar multiple of $\Phi_{2p}$.  The former polynomial is
anti-palindromic and the latter palindromic, so comparison of leading and
constant coefficients forces the scalar to vanish.  The disjoint coefficient
pairs of $g$ then give $c_r=0$ for every $r$.
\end{proof}

For a lower word of length $2p-1$, sine indices $1,\ldots,2p-1$ split into
the free central index $p$ and, for $1\le r\le h$, the four-position block
\[
  \{r,p-r,p+r,2p-r\}.
\]
The coefficient of $\sin(r\pi/p)$ is therefore
\begin{equation}
  v(u_r)+v(u_{p-r})-v(u_{p+r})-v(u_{2p-r})\in\Z^m.                        \label{eq:block-vector}
\end{equation}

\begin{lemma}[Cross-polytope additive energy]
\label{lem:cross-energy}
\leavevmode\par\noindent
The number of ordered quadruples $(x_1,x_2,x_3,x_4)\in V_m^4$ satisfying
$x_1+x_2=x_3+x_4$ is
\begin{equation}
  E(V_m)=6m(2m-1).
  \label{eq:cross-energy}
\end{equation}
\end{lemma}

\begin{proof}
Count ordered pairs by their sum.  The zero sum has multiplicity $2m$.
Each sum $\pm2e_i$ has multiplicity one, contributing $2m$.  For each
unordered pair of distinct coordinate axes and each independent choice of
signs, a sum $\pm e_i\pm e_j$ has multiplicity two.  There are
$4\binom m2$ such sums.  Thus
\[
  E(V_m)=(2m)^2+2m+4\binom m2\,2^2
        =6m(2m-1).
\]
\end{proof}

\begin{theorem}[Twice-prime structural zeros and firings]
\label{thm:twice-prime-structural}
Let $q=2m$, $k=2p$, $p$ an odd prime, and $h=(p-1)/2$.  The number of
structural lower zeros is
\begin{equation}
  Z_{\mathrm{str}}(q,2p)=q\,[6m(2m-1)]^h.                                \label{eq:zstruct}
\end{equation}
For a table whose magnitudes are linearly independent over $K_{2p}^+$, this
is the exact lower-zero count.  The direct descent then has
\begin{equation}
  F_{\mathrm{lower}}(q,2p)
  =\frac{q^{2p-1}-Z_{\mathrm{str}}(q,2p)}4                               \label{eq:firing-count}
\end{equation}
physical lower firings.
\end{theorem}

\begin{proof}
By \Cref{lem:prime-sines}, componentwise lower vanishing is equivalent to
the independent vanishing of~\eqref{eq:block-vector} in every one of the $h$
blocks.  Each block has $E(V_m)=6m(2m-1)$ ordered assignments by
\Cref{lem:cross-energy}; the central letter has sine coefficient zero and is
free, giving the factor $q$.  This proves~\eqref{eq:zstruct}.  Field
genericity turns structural into total lower vanishing by
\Cref{thm:component-field}.

Letterwise complementation changes the sign of every lower value.  Thus the
nonzero states split equally between the two signs.  Reverse complement
acts freely on the positive states and the self-dual ideal chooses exactly
one state from each pair.  Hence the firing count is one quarter of the
nonzero lower-state count, proving~\eqref{eq:firing-count}.
\end{proof}

The factor $q$ in~\eqref{eq:zstruct} is load-bearing: it is the free central
coordinate.  The count is for ordered letter assignments, and the firing
denominator is four rather than two.

\begin{corollary}[Closed structural-zero density]
\label{cor:structural-zero-density}
Under the hypotheses of \Cref{thm:twice-prime-structural},
\begin{equation}
  Z_{\mathrm{str}}(q,2p)=q\,[3q(q-1)]^h,
  \qquad
  \frac{Z_{\mathrm{str}}(q,2p)}{q^{2p-1}}
  =\left(\frac{3(q-1)}{q^3}\right)^h .                                  \label{eq:structural-density}
\end{equation}
\end{corollary}

\begin{proof}
Substitute $q=2m$ into $6m(2m-1)=3q(q-1)$.  Since
$p=2h+1$, the lower-word length is $2p-1=4h+1$; division by
$q^{4h+1}$ gives the second identity.
\end{proof}

\begin{theorem}[Single-odd-prime structural embedding words and PCRs]
\label{thm:twice-prime-embedding}
Let $q=2m$, let $p$ be an odd prime, and let
\[
  k=2^b p^a,\qquad
  r=2^{b-1}p^{a-1},\qquad a,b\ge1.
\]
Put
\[
  M_p(q)=q^p+q+2^{p-1}q(q-2).
\]
The number of componentwise structural embedding-zero words is
\begin{equation}
  Z_{\mathrm{emb,str}}(q,k)=M_p(q)^r.                                   \label{eq:embedding-word-count}
\end{equation}
The number of their rotation orbits is
\begin{equation}
  N_{\mathrm{emb,str}}(q,k)
  =\frac1k\left(
    M_p(q)^r+
    \sum_{\substack{d\mid k\\d<k}}\varphi(k/d)q^d
  \right).                                                              \label{eq:embedding-pcr-count}
\end{equation}
In particular, when $a=b=1$, this becomes
\begin{equation}
  N_{\mathrm{emb,str}}(q,2p)
  =\frac{2q^p+pq+(p-1)q^2+2^{p-1}q(q-2)}{2p}.                           \label{eq:embedding-pcr-twice-prime}
\end{equation}
If the magnitudes are independent over $K_k$, the formulas count every scalar
embedding-zero word and PCR.
\end{theorem}

\begin{proof}
Set $\zeta=\zeta_k$ and $\xi=\zeta^r$, so that $\xi$ is a primitive
$2p$th root.  The standard prime-power identity and the degree calculation
give
\[
  \Phi_k(X)=\Phi_{2p}(X^r),\qquad
  [\Q(\zeta):\Q(\xi)]=r.
\]
Thus $1,\zeta,\ldots,\zeta^{r-1}$ is a basis of $\Q(\zeta)$ over
$\Q(\xi)$.  Writing the component vector at position $s+rt$ as $x_{s,t}$,
we obtain
\[
  \sum_{j=0}^{k-1}x_j\zeta^j
  =\sum_{s=0}^{r-1}\zeta^s
     \left(\sum_{t=0}^{2p-1}x_{s,t}\xi^t\right).
\]
Consequently the full embedding vanishes componentwise exactly when each of
the $r$ disjoint length-$2p$ blocks vanishes componentwise.

For one block, $\xi^p=-1$, so vanishing is equivalent to
\[
  \sum_{t=0}^{p-1}(x_{s,t}-x_{s,t+p})\xi^t=0.
\]
In every coordinate this is a rational polynomial of degree at most $p-1$.
The minimal polynomial
$\Phi_{2p}(z)=1-z+\cdots+z^{p-1}$ has the same degree, so there is a vector
$v$ such that
\begin{equation}
  x_{s,t}-x_{s,t+p}=(-1)^t v,\qquad 0\le t<p.                          \label{eq:alternating-difference}
\end{equation}
If $n(v)$ counts ordered pairs $(c,d)\in V_m^2$ with $c-d=v$, the block count
is $\sum_v n(v)^p$.  The difference histogram has multiplicity $q$ at zero,
multiplicity one at each of the $q$ values $\pm2e_i$, and multiplicity two at
each of the $q(q-2)/2$ signed two-axis differences.  This gives
the block count $M_p(q)$.  Independence of the $r$ blocks proves
\eqref{eq:embedding-word-count}.

For the orbit count, apply Burnside to this rotation-invariant zero set.
Every word fixed by a nonidentity shift is periodic with period dividing
$d=\gcd(s,k)<k$; its embedding contains the vanishing geometric factor
$1+\zeta^d+\cdots+\zeta^{k-d}$.  There are $\varphi(k/d)$ shifts with this
gcd and each fixes $q^d$ words.  Adding the identity contribution and
dividing by $k$ proves \eqref{eq:embedding-pcr-count}.  At $k=2p$, the proper
divisors $1,2,p$ give \eqref{eq:embedding-pcr-twice-prime}.  The final
assertion is \Cref{thm:component-field}.
\end{proof}

\begin{corollary}[Rational lower energy and the structural floor]
\label{cor:rational-lower-energy}
Under the same twice-prime notation, let the distinct positive magnitudes
$\beta_i$ be rational.  Put
\[
  S_\beta=\{\pm\beta_1,\ldots,\pm\beta_m\}.
\]
If
\[
  E(S_\beta)=\#\{(a,b,c,d)\in S_\beta^4:a+b=c+d\},
\]
then the scalar lower-zero count is
\begin{equation}
  Z_{\mathrm{lower}}(\beta,2p)=q\,E(S_\beta)^h.                        \label{eq:rational-energy-count}
\end{equation}
It attains the structural floor $q[3q(q-1)]^h$ exactly when the projection
$\pm e_i\mapsto\pm\beta_i$ creates no new two-sum equality, equivalently
when it is a Freiman $2$-isomorphism on $V_m$.  In particular,
$\beta_i=B^{i-1}$ attains the floor for every integer $B\ge4$.  The threshold
cannot be replaced uniformly by $B=3$.
\end{corollary}

\begin{proof}
For rational magnitudes, \Cref{lem:prime-sines} makes lower vanishing
equivalent to one scalar two-sum equality in each of the $h$ independent
blocks; the central letter is free.  This proves
\eqref{eq:rational-energy-count}.  The projection from $V_m$ to $S_\beta$ is
a bijection and preserves every structural two-sum relation, so equality with
the structural energy $E(V_m)=3q(q-1)$ holds exactly when it creates no
additional relation.

Now let $\beta_i=B^{i-1}$ with $B\ge4$.  After cancelling identical signed
terms from a scalar two-sum equality, a largest uncancelled magnitude on only
one side exceeds the sum of the at most three smaller terms.  Equal largest
terms with the same sign would already have cancelled, while opposite largest
signs require the smaller terms to bridge at least twice that magnitude.
The only remaining cancellations are the structural opposite-pair relations.
Thus the projection is a Freiman $2$-isomorphism.  For $B=3$ and $m=2$, the
nonstructural equality $3+(-1)=1+1$ shows that no uniform base-three statement
is possible.
\end{proof}

The corollary is deliberately finite-additive.  Classification of all
energy hyperplanes, chambers, or optimal magnitude systems lies outside this
article.

\subsection{Certificate-preserving DNA resonance}
\label{sec:dna-certificates}

Abstract divisibility by a cyclotomic polynomial is not a DNA word witness.
To obtain a reversible statement, we retain position, complement pair, sign,
and selector-family information throughout the translation.

For a DNA word $w=w_0\cdots w_{n-1}$ define signed one-hot coordinates
$(h_j,\ell_j)$ by
\[
  A\mapsto(-1,0),\quad C\mapsto(0,-1),\quad
  G\mapsto(0,1),\quad T\mapsto(1,0).
\]
Thus $|h_j|+|\ell_j|=1$ and $s(w_j)=\rho h_j+\ell_j$.  Put
\begin{equation}
  H_w(z)=\sum_{j=0}^{n-1}h_jz^{j+1},\qquad
  L_w(z)=\sum_{j=0}^{n-1}\ell_jz^{j+1}.                                 \label{eq:HL}
\end{equation}
Reverse complement acts transparently:
\begin{equation}
  H_{\RC w}(z)=-z^{n+1}H_w(z^{-1}),\qquad
  L_{\RC w}(z)=-z^{n+1}L_w(z^{-1}).                                     \label{eq:HLrc}
\end{equation}

Each equality role uses a frozen Laurent coefficient template.  Up to a
nonzero scalar, the templates are
\begin{center}
\begin{tabular}{ll}
\toprule
Role & coefficient at position $j$ \\
\midrule
embedding zero & $z^{j+1}$ \\
seed real & $z^{j+1}+z^{-(j+1)}$ \\
seed imaginary / lower lambda & $z^{j+1}-z^{-(j+1)}$ \\
lower midpoint & $z^{j+1}+z^{-(j+1)}-2$ \\
\bottomrule
\end{tabular}
\end{center}
The lower roles use $0\le j\le k-2$; the seed roles use the relevant
length-$k$ rotation.  Multiplication by a monomial or a fixed nonzero scalar
does not alter the equality.

\begin{definition}[Realized selector certificate]
A certificate is the tuple consisting of the labelled word, its equality
role and rotation, all signed one-hot coordinates, and the resulting Laurent
polynomials $A(z),B(z)$ obtained by inserting respectively $h_j$ and
$\ell_j$ into the role template.  Its scalar equality is
\begin{equation}
  \rho A(\zetaK)+B(\zetaK)=0.                                            \label{eq:certificate-equality}
\end{equation}
\end{definition}

\begin{theorem}[Certificate-preserving DNA translation]
\label{thm:dna-certificate}
For every frozen DNA selector equality, the map above has the following
properties.
\begin{enumerate}
  \item The original equality holds exactly when
        \eqref{eq:certificate-equality} holds.
  \item It is structural exactly when $A(\zetaK)=B(\zetaK)=0$.
  \item If $A(\zetaK)=0$ and $B(\zetaK)\ne0$, no ratio satisfies it.
        Otherwise every nonstructural equality has the unique candidate
        \[
          \rho=-\frac{B(\zetaK)}{A(\zetaK)},
        \]
        which must additionally be real and greater than one.
  \item Suppose this candidate belongs to $K_k$ and is represented in a
        fixed canonical cyclotomic coordinate as
        $\rho=U(\zetaK)/d$, with $U\in\Z[z,z^{-1}]$ and $d\in\Z_{>0}$.
        Then, after multiplication by a sufficient monomial to remove
        negative exponents,
        \begin{equation}
          \PhiK(z)\mid z^N\bigl(U(z)A(z)+dB(z)\bigr)\quad\text{in }\Z[z]. \label{eq:certificate-divisibility}
        \end{equation}
        Conversely, this divisibility implies the scalar equality for the
        same retained certificate.
\end{enumerate}
\end{theorem}

\begin{proof}
Substitution $s(w_j)=\rho h_j+\ell_j$ into the role's linear equality gives
\eqref{eq:certificate-equality} term by term, proving the first assertion.
The next two assertions are the exhaustive alternatives for the two
evaluated coefficients.  When $A(\zetaK)\ne0$, solving a linear equation in
$\rho$ gives the unique candidate.

For the last assertion, multiply
$\rho A(\zetaK)+B(\zetaK)=0$ by $d$ and substitute the represented value of
$\rho$.  Clearing Laurent exponents gives an integer polynomial vanishing at
the primitive root $\zetaK$.  Its minimal polynomial over $\Q$ is $\PhiK$,
so divisibility follows.  Conversely, divisibility implies vanishing at
$\zetaK$ and hence the original scalar equality.  Because the certificate is
retained, the converse returns to the same labelled word and equality role;
it does not turn an arbitrary divisible polynomial into a DNA witness.
\end{proof}

\begin{theorem}[Typed Galois covariance of equality certificates]
\label{thm:galois-certificate}
Let $\sigma_t\in\operatorname{Gal}(K_k/\Q)$ be defined by
$\sigma_t(\zetaK)=\zetaK^t$, where $\gcd(t,k)=1$.  Transport a typed
certificate $C$ by carrying every signed coefficient, role tag, and rotation
tag at exponent $e$ to the residue $te\bmod k$; denote the resulting typed
certificate by $D_tC$.  Then
\begin{equation}
  A_{D_tC}(\zetaK)=\sigma_t(A_C(\zetaK)),\qquad
  B_{D_tC}(\zetaK)=\sigma_t(B_C(\zetaK)).                               \label{eq:galois-coefficients}
\end{equation}
Whenever $A_C(\zetaK)\ne0$, its equality candidate transforms as
\begin{equation}
  -\frac{B_{D_tC}(\zetaK)}{A_{D_tC}(\zetaK)}
  =\sigma_t\!\left(-\frac{B_C(\zetaK)}{A_C(\zetaK)}\right).            \label{eq:galois-candidate}
\end{equation}
Thus the unfiltered set of typed realized equality candidates is closed under
the Galois action.
\end{theorem}

\begin{proof}
For an exponent residue $e$, the four role templates are
\[
 z^e,\qquad z^e+z^{-e},\qquad z^e-z^{-e},\qquad
 z^e+z^{-e}-2.
\]
Evaluation of the corresponding template at exponent $te$ is exactly the
$\sigma_t$-image of its evaluation at $e$; the rational constant $-2$ is
fixed.  Multiplication by a unit permutes all residues for embedding and seed
certificates and all nonzero residues for lower certificates, so the
transport is again typed in the same role.  Integer linearity gives
\eqref{eq:galois-coefficients}, and division in $K_k$ gives
\eqref{eq:galois-candidate}.
\end{proof}

This theorem is intentionally prior to the selector's order tests.  Galois
automorphisms need not preserve positivity: at $k=10$,
$1+2\cos(2\pi/5)>1$ is carried by $\sigma_3$ to
$1+2\cos(6\pi/5)<1$.  Therefore no Galois invariance of the admissible
$\rho>1$ slice, complete sign covector, or terminal MDS follows.

General divisibility criteria and classifications of abstract root-of-unity
relations~\cite{Mann1965,ConwayJones1976,LamLeung2000,KoleyArikatla2019,DeCarliLaporta2026}
can now be applied as filters.  They become word theorems only after their
coefficient hypotheses are checked against this certificate image.

\subsection{Rational twice-prime lower resonances}
\label{sec:rational-classification}

We now specialize to DNA, $k=2p$ with $p$ an odd prime, and rational
$\rho>1$.  The statement concerns only the lower form $\lambda_s$.

In one prime-sine block, the two letters on the positive side and the two on
the negative side contribute sums of two vertices of
$V_2=\{\pm e_H,\pm e_L\}$.  Under scalar evaluation
\[
  \omega_\rho(x_H,x_L)=\rho x_H+x_L,
\]
the possible nonzero absolute pair-sum values are
\begin{equation}
  2\rho,\qquad \rho+1,\qquad \rho-1,\qquad 2.                            \label{eq:pair-sum-values}
\end{equation}

\begin{lemma}[Unique rational block collision]
\label{lem:rho-three}
For rational $\rho>1$, two distinct vector sums in $V_2+V_2$ have the same
scalar value under $\omega_\rho$ only when $\rho=3$.  At $\rho=3$ the only
new equality in absolute value is $\rho-1=2$.
\end{lemma}

\begin{proof}
Apart from zero and sign, distinct scalar pair sums are the four expressions
in~\eqref{eq:pair-sum-values}.  Pairwise equality among them has no solution
$\rho>1$ except $\rho-1=2$, which gives $\rho=3$.  Equality to the negative
of another positive value is impossible.  Direct inspection of the signed
pair sums proves the claim.
\end{proof}

At $\rho=3$, the exceptional ordered blocks, including exchange of the two
sides, are generated by
\begin{equation}
  (T,C),(C,T)\ \longleftrightarrow\ (G,G),
  \qquad
  (A,G),(G,A)\ \longleftrightarrow\ (C,C).                               \label{eq:exceptional-blocks}
\end{equation}
There are eight ordered side-aware patterns in total.

\begin{theorem}[Rational twice-prime lower-resonance classification]
\label{thm:rational-twice-prime}
Let $p$ be an odd prime, $k=2p$, $h=(p-1)/2$, and let $\rho>1$ be rational.
Then every realized lower zero is structural unless $\rho=3$.  At
$\rho=3$, a lower word is zero exactly when every prime-sine block is either
structural or one of the eight exceptional blocks in
\eqref{eq:exceptional-blocks}.  It is accidental exactly when at least one
block is exceptional.  Consequently
\begin{align}
  Z_{\mathrm{str}}(4,2p)&=4\cdot36^h,                                    \label{eq:dna-zstruct}\\
  Z_{\mathrm{tot}}(3;4,2p)&=4\cdot44^h,                                  \label{eq:dna-ztotal}\\
  Z_{\mathrm{acc}}(3;4,2p)&=4(44^h-36^h).                                \label{eq:dna-zacc}
\end{align}
The corresponding physical firing counts are
\begin{align}
  F_{\rho\ne3}(4,2p)&=4^{2p-2}-36^h,                                    \label{eq:dna-fgeneric}\\
  F_{\rho=3}(4,2p)&=4^{2p-2}-44^h.                                      \label{eq:dna-fthree}
\end{align}
\end{theorem}

\begin{proof}
By \Cref{lem:prime-sines}, the full lower form vanishes exactly when the
scalar coefficient of every prime-sine block vanishes.  If the two vector
sums in a block are equal, the block is structural.  If they differ but have
equal scalar values, \Cref{lem:rho-three} forces $\rho=3$, and direct use of
the signed one-hot certificate gives exactly
\eqref{eq:exceptional-blocks}.  This proves the classification without
forgetting the realizing letters.

For DNA, \Cref{lem:cross-energy} gives $36$ structural ordered assignments
per block.  At $\rho=3$ there are eight additional assignments, hence $44$.
The $h$ blocks are independent and the central letter is free, giving
\eqref{eq:dna-zstruct} and \eqref{eq:dna-ztotal}; subtraction gives
\eqref{eq:dna-zacc}.  Finally apply the quartering argument of
\Cref{thm:twice-prime-structural} to the total zero count, yielding
\eqref{eq:dna-fgeneric} and \eqref{eq:dna-fthree}.
\end{proof}

For $p=3$, the theorem gives $144$ structural zeros, $176$ total zeros at
$\rho=3$, and $32$ accidental zeros.  The firing counts are respectively
$220$ and $212$.  These numbers are checks of the theorem, not its proof.
The tempting ratio $\rho=2$ is not exceptional: the four positive quantities
in~\eqref{eq:pair-sum-values} are then $4,3,1,2$, all distinct.

\begin{corollary}[Scoped twice-prime DNA trichotomy]
\label{cor:twice-prime-dna-trichotomy}
Fix $k=2p$ with $p$ an odd prime and consider only the DNA
\role{lower-lambda} equality family.  Then:
\begin{enumerate}
  \item if $\rho\notin K_{2p}^+$, every lower zero is structural;
  \item if $\rho>1$ is rational, an accidental lower zero exists if and only
        if $\rho=3$; and
  \item among ratios not decided by these two clauses, only
        $(K_{2p}^+\setminus\Q)\cap(1,\infty)$ remains.
\end{enumerate}
The third clause is an exact residual domain, not an existence assertion.
\end{corollary}

\begin{proof}
The first clause is the necessary field gate of
\Cref{cor:dna-field-gate}.  The second is
\Cref{thm:rational-twice-prime}.  Partitioning the admissible real ratios
$\rho>1$ by field membership and rationality leaves precisely the set in the
third clause; field membership alone remains only necessary.
\end{proof}

\subsection{Exact direct-membership complexity}
\label{sec:complexity}

The direct formula~\eqref{eq:terminal-selector} avoids materializing the MDS,
but an exact complexity statement requires a literal representation of every
real algebraic input.  We use the following model.

Let a real algebraic number $\alpha$ be supplied by a square-free polynomial
$f\in\Z[x]$, normalized to have positive leading coefficient, and a rational
isolating interval selecting $\alpha$.  Put $e=\deg f$.  Each positive
magnitude is represented by a dense coefficient list as
\[
  \beta_i=\frac{b_i(\alpha)}{d_i},\qquad
  b_i\in\Z[x],\quad \deg b_i<e,\qquad d_i\in\Z_{>0}.
\]
The complement table, a total alphabet order, even $k\ge4$, and the queried
word are explicit.  Let $L$ denote the total bit length of this input.
Degrees and every coefficient are encoded explicitly; in particular
$e=O(L)$.

\begin{theorem}[Dense variable-degree polynomial-bit membership]
\label{thm:membership-complexity}
Preprocessing time, per-word query time, and working memory for membership in
the direct MDS of \Cref{thm:imported-selector} are polynomial in $k$, $q$,
and $L$, even though $e$ is part of the input.  The algorithm is exact and
stores no table of size $q^{k-1}$ or $q^k$.
\end{theorem}

\begin{proof}
Put $c=2\cos(2\pi/k)$.  Its defining polynomial and an isolating interval can
be computed from $\Phi_k$ in polynomial bit complexity in $k$: the degree is
at most $\varphi(k)/2\le k/2$, and the required coefficient bit sizes are
polynomial in $k$.  Write $\mu_k\in\Z[y]$ for the square-free minimal
polynomial selecting $c$ and $\delta=\deg\mu_k$; thus
$\delta=\varphi(k)/2$ and $\mu_k$ is monic.  The recurrences
\[
  2\cos(j\theta)=C_j(c),\qquad
  \frac{\sin(j\theta)}{\sin\theta}=U_{j-1}(c/2),
  \qquad \theta=2\pi/k,
\]
where $C_0(x)=2$, $C_1(x)=x$, and
$C_{j+1}(x)=xC_j(x)-C_{j-1}(x)$; equivalently,
$C_j(x)=2T_j(x/2)$ for the standard Chebyshev polynomial $T_j$.  Express
every real, normalized imaginary, lower-lambda, and midpoint branch
as
\begin{equation}
  \operatorname{sgn} G(\alpha,c)                                        \label{eq:bivariate-sign}
\end{equation}
after multiplication by known positive denominators.  Here
$G\in\Z[x,y]$ has degree less than $e$ in $x$, degree $O(k)$ in $y$, and
coefficient bit length polynomial in $k+L$.  These bounds follow by the
Chebyshev recurrences and by summing at most $k$ represented weights.

Before invoking the sign routine, reduce $G$ in the two algebraic
coordinates.  Pseudo-division in $x$ by $f$ replaces $G$ by an integral
remainder of $x$-degree less than $e=\deg f$, after multiplication by a known
positive power of the leading coefficient of $f$.  Division in $y$ by
the monic polynomial $\mu_k$ then gives an integral representative
$\widetilde G$ of $y$-degree less than $\delta$.  These operations preserve
the value sign at $(\alpha,c)$, including zero.  The two reductions use a
number of dense integer-polynomial operations polynomial in $e+k$.
Standard pseudo-division height bounds, resultant construction of $\mu_k$,
square-free factorization, and real-root isolation keep all degrees and
coefficient bit lengths polynomial in $e+k+L$, hence in $k+L$.

Put $d_2=\max(e,\delta)$ and
$d_1=\max(\deg_x\widetilde G,\deg_y\widetilde G)$; then $d_1<d_2$ unless
$\widetilde G$ is constant, whose sign is immediate.  The exact equal-degree
format of the sign theorem can be met without changing the selected value.
If one variable degree of $\widetilde G$ is below $d_1$, multiply by the
required power of a rational linear factor that is positive throughout that
variable's isolating interval, and clear its positive denominator.  The
resulting polynomial has bidegree exactly $(d_1,d_1)$ and the same sign at
$(\alpha,c)$.  If $e<d_2$ or $\delta<d_2$, multiply the corresponding
defining polynomial by enough distinct integral linear factors whose roots
lie outside its isolating interval.  This preserves square-freeness and the
selected algebraic number while making both defining degrees exactly $d_2$.
The added integers can be chosen with polynomial bit length.

Use a common coefficient-height bound $\tau$ for the padded defining
polynomials, their isolating intervals, and the sign polynomial.  Theorem~37
of Emiris and Tsigaridas~\cite{EmirisTsigaridas2005} now applies literally;
its bit bound $\widetilde O(d_1^3d_2^3\tau)$ is polynomial in $k+L$ because
$d_1,d_2$, and the common height bound $\tau$ are polynomially bounded by the
dense explicit input.

A nonzero seed query uses a constant number of such branch signs per tested
rotation.  In the zero-PCR branch, at most $k$ distinct rotations and their
reverse complements are inspected to apply the deterministic tie rule.  The
two endpoint values $a_s(\tail(w))$ and $a_s(\head(w))$ each require one
lower-lambda sign, one midpoint sign, and, only at equality, a lexicographic
comparison.  Thus only polynomially many polynomial-bit operations are used
per query, and all stored words and polynomials have polynomial size.
\end{proof}

The result is a membership theorem in the dense explicit model.  A sparse
syntax that hides an exponentially large degree, or an unpriced
transcendental/comparison oracle, is outside the theorem.  Listing all
selected words necessarily has exponential output size in general, so no
polynomial-time full materialization or practical-throughput claim follows.

\subsection{Signed cyclotomic blocks}\label{ext:sec:blocks}
The tensor kernel in this section is classical; compare Martin--Reiner \cite{MartinReiner2005} and the finite-difference criterion of De Carli--Laporta \cite{DeCarliLaporta2026}. The bounded one-hot realization developed from it is stated separately.

Write
\[
k=2^b\prod_{i=1}^t p_i^{a_i},\quad
n=2\prod_{i=1}^t p_i,\quad r=k/n,
\]
where the $p_i$ are distinct odd primes. Thus $\Phi_k(X)=\Phi_n(X^r)$ and $[\Q(\zeta_k):\Q(\zeta_n)]=r$. Every rational-coefficient polynomial decomposes uniquely as
\[
f(X)=\sum_{a=0}^{r-1}X^a f_a(X^r),\qquad
f(\zeta_k)=0\iff f_a(\zeta_n)=0\quad\text{for all }a.
\]
For a squarefree even block $n=2N$, antipodal pairing gives coefficients in
\[
D_m=V_m-V_m=V_m+V_m.
\]
Indeed $\zeta_{2N}^j=(-1)^j\zeta_N^{cj}$ for a unit $c$ modulo odd $N$; signs and a coordinate permutation preserve the difference alphabet and its multiplicities. After CRT, the coefficient array is indexed by $\prod_i\{0,\ldots,p_i-1\}$.

\begin{lemma}[Anchored mixed differences]\label{ext:lem:mixed}
Let $c_{j_1,\ldots,j_t}$ have rational scalar or rational vector coefficients. Its evaluation at the product of primitive $p_i$th roots is zero exactly when every full anchored mixed difference vanishes. Each such difference is an alternating sum of $2^t$ entries, choosing one nonanchor index and the anchor $p_i-1$ in each coordinate.
\end{lemma}
\begin{proof}
For prime $p$, the only relation among $1,\zeta_p,\ldots,\zeta_p^{p-1}$ is their sum. Eliminating the last root replaces coefficients by $c_j-c_{p-1}$. The products of the remaining powers over the distinct primes are a rational basis: their number is $\prod_i(p_i-1)=\varphi(N)$, by the cyclotomic degree and CRT. Repeating elimination yields precisely the full mixed differences. Vector evaluation is componentwise.
\end{proof}

\begin{lemma}[One-hot realization of a bounded defect]\label{ext:lem:realization}
Every integer vector $v$ with even $\norm v\le2^{t+1}$ is a full mixed difference of a $D_m$-valued array for which every full anchored difference is the same $v$. Every entry of the array can be assigned to an actual ordered pair of letters. If a projection kills $v$, that scalar block vanishes; if $v\ne0$, it is not componentwise zero.
\end{lemma}
\begin{proof}
Express $v$ as a sum of exactly $2^{t+1}$ vectors in $V_m$: use $\norm v$ signed units and pad by opposite pairs. Group these into $2^t$ pairs and call their sums $d_\epsilon\in D_m$, indexed by $\epsilon\in\{0,1\}^t$. Put $c_\epsilon=(-1)^{|\epsilon|}d_\epsilon$, with the sign convention adjusted uniformly to the chosen difference orientation. Extend to the full grid by mapping each nonanchor coordinate to $0$ and its anchor to $1$. Every mixed difference is $v$. Since $D_m$ is centrally symmetric and consists of ordered letter differences, assign letters to each antipodal pair. No grid entry or word position is omitted.
\end{proof}
For $t=0$, this is the single antipodal difference. A block lifts to higher prime powers by putting it in one residue class modulo $r$ and filling each other class by a constant word, which vanishes componentwise.

\subsection{All rational DNA embedding resonances}\label{ext:sec:farey}
\begin{theorem}[Farey spectrum]\label{ext:thm:farey}
Let $k\ge4$ be even, with $t$ distinct odd prime divisors. For a reduced rational $\rho=a/b>1$, an accidental DNA embedding zero exists if and only if
\[
\begin{cases}
a+b\le2^{t+1},&a,b\text{ both odd},\\
a+b\le2^t,&a,b\text{ of opposite parity}.
\end{cases}                                                    \tag{F}
\]
Equivalently,
\[
\boxed{\E_t=\left\{\frac{v+u}{v-u}:0<u<v\le2^t,\ (u,v)=1\right\}.}
\]
In particular the spectrum depends only on the number of distinct odd primes, not their values or multiplicities.
\end{theorem}
\begin{proof}
Reduce to squarefree blocks. An accidental zero has a nonzero vector mixed difference $v$ killed by $(a,b)$, hence $v=j(b,-a)$ for a nonzero integer $j$. Each mixed difference is a signed sum of $2^t$ elements of $D$, so its $\ell_1$ norm is even and at most $2^{t+1}$. If $a+b$ is even, the least allowed $|j|$ is $1$; otherwise it is $2$. This gives (F). Conversely choose this least $j$ and apply Lemma~\ref{ext:lem:realization}, then the prime-power lift. The resulting one-hot word has scalar embedding zero and a nonzero component embedding. Finally reduce $(a-b)/(a+b)=u/v$. Its denominator is $(a+b)/2$ when both are odd and $a+b$ otherwise. Condition (F) is precisely $v\le2^t$.
\end{proof}
\begin{corollary}
\[
|\E_t|=\sum_{v=2}^{2^t}\varphi(v),\quad
\min\E_t=\frac{2^t+1}{2^t-1},\quad
\max\E_t=2^{t+1}-1\quad(t\ge1).
\]
The first spectra are
\[
\E_0=\varnothing,\qquad\E_1=\{3\},\qquad
\E_2=\{5/3,2,3,5,7\};\qquad |\E_3|=21.
\]
Every rational DNA ratio is eventually an embedding resonance at some even order. Its minimum required number of distinct odd primes is $\lceil\log_2(a+b)\rceil-1$ for two odd entries, and $\lceil\log_2(a+b)\rceil$ otherwise.
\end{corollary}
This closes the rational \emph{embedding} existence question at all even orders. It does not classify the full terminal chamber diagram at these orders.

\subsection{The finite-additive criterion and an exact small arrangement}\label{ext:sec:freiman}
\begin{theorem}[General rational embedding floor]\label{ext:thm:freiman}
For rational magnitudes and $t$ distinct odd prime factors, the embedding sector attains its structural floor exactly when $V_m\to\{\pm\beta_1,\ldots,\pm\beta_m\}$ is a Freiman $2^t$-isomorphism: no new equality between two sums of $2^t$ signed units is created. Integer geometric magnitudes $\beta_i=B^{i-1}$ attain the floor whenever $B\ge2^{t+1}$. This uniform integer-base threshold is sharp for $m\ge2$.
\end{theorem}
\begin{proof}
By the mixed-difference lemma, the relevant coefficient defects are exactly the even-norm integer vectors with norm at most $M=2^{t+1}$. They are precisely differences of two $2^t$-term sums from $V_m$; central symmetry and opposite-pair padding prove both directions. Lemma~\ref{ext:lem:realization} proves necessity as well as sufficiency on actual words. For a nonzero relation among powers of $B$, take its largest nonzero index $j$. The lower terms have absolute sum at most $(M-|c_j|)B^{j-1}$, whereas the leading term is at least $|c_j|B^j$. The latter is strictly larger for $B\ge M$. At $B=M-1$, the nonzero relation $B e_1-e_2$ has norm $M$ and even parity, so realization produces an accidental zero.
\end{proof}

\begin{proposition}[Irredundant additive wall list]\label{ext:prop:normal}
Put $M=2^{t+1}$. Up to sign, the complete distinct additive walls are $c\cdot\beta=0$, where $c\in\Z^m$ is primitive and nonzero, with
\[
\norm c\le M\ \text{if }\norm c\text{ is even};\qquad
\norm c\le M/2\ \text{if }\norm c\text{ is odd}.
\]
A wall meets $0<\beta_1<\cdots<\beta_m$ exactly when the suffix sums $\sum_{i=j}^m c_i$ take both positive and negative values. After this filter the distinct wall list is irredundant for the additive failure locus in that cone.
\end{proposition}
\begin{proof}
The least even-norm multiple of a primitive normal is itself or twice itself according to parity. Write $\beta_i=\delta_1+\cdots+\delta_i$, with all $\delta_j>0$. Then $c\cdot\beta=\sum_j\delta_j\sum_{i=j}^m c_i$. This has a zero in the open positive cone precisely under the stated mixed-sign condition. A distinct intersecting hyperplane has relatively open points not covered by the finitely many other hyperplanes. The rational structure also supplies rational points there.
\end{proof}
The equivalence to the cyclotomic embedding floor here assumes rational magnitudes. The additive arrangement itself is defined for real magnitudes, but it must not be substituted for all algebraic cyclotomic equalities.

\paragraph{A complete three-magnitude instance.}
For Freiman order $2$ and $0<x<y<z$, the walls are exactly
\[
y=3x,\quad z=3x,\quad z=3y,\quad 2y=x+z,\quad
z=2x+y,\quad z=x+2y.
\]
Normalize $x=1$, $u=y/x>1$, $v=z/x>u$. Their interior intersections are
$(2,3),(3,5),(3,7),(3,9)$, of multiplicities $2,3,2,2$. Adding lines inside the convex cone gives
\[
1+6+\bigl[(2-1)+(3-1)+(2-1)+(2-1)\bigr]=12
\]
open chambers. There are $6+(2+3+2+2)=15$ one-dimensional faces and four vertices. This is an exact additive-floor arrangement (and, by the preceding theorem, the rational lower-floor arrangement at $k=2p,q=6$), not the full terminal arrangement.

\subsection{Exact embedding counts with two odd primes}\label{ext:sec:counts}
Let $n(d)$ be the number of ordered pairs in $V_m^2$ with difference $d$. For structural counting retain vector $d$. For rational weights aggregate multiplicities after scalar projection.

\begin{theorem}[Rectangular counting formula]\label{ext:thm:count}
At $k=2p\ell$, with two distinct odd primes, the corresponding number of zero words is
\[
Z_{p,\ell}(n)=
\sum_{(b_1,\ldots,b_\ell)\in D_m^\ell}
\left(\prod_{j=1}^{\ell}n(b_j)\right)
\left(\sum_{a\in D_m-D_m}\prod_{j=1}^{\ell}n(a+b_j)\right)^{p-1},                 \tag{C}
\]
where $n$ is extended by zero outside its support. For scalar counting the alphabet and difference set in (C) are their projected versions. At $k=2^bp^a\ell^c$ the count is the $(k/(2p\ell))$th power of (C).
\end{theorem}
\begin{proof}
The two-dimensional anchored-difference kernel consists exactly of arrays $c_{ij}=a_i+b_j$. Fix the gauge $a_1=0$, so $b$ is the actual first row and is unique. Each other row independently chooses its unique translating value $a_i$; its number of letter-pair realizations is the product of entry multiplicities. Any feasible shift lies in $D_m-D_m$. Multiply row weights and sum. The rational prime-power block decomposition is independent in each of the $k/(2p\ell)$ position classes, giving the power.
\end{proof}
For DNA at $k=30$ this gives:
\begin{center}\begin{tabular}{lrr}\toprule
Ratio & Total embedding-zero words & Accidental words\\\midrule
Structural floor & 21,566,097,316 & 0\\
$5/3$ & 21,573,498,016 & 7,400,700\\
$2$ & 27,518,030,956 & 5,951,933,640\\
$3$ & 288,112,407,796 & 266,546,310,480\\
$5$ & 22,778,390,836 & 1,212,293,520\\
$7$ & 21,566,157,256 & 59,940\\\bottomrule
\end{tabular}\end{center}
These values were independently evaluated by first-row enumeration and first-row histograms; no enumeration of $4^{30}$ words was used.

\paragraph{One odd prime.}
For DNA at $k=2p$, structural coefficients must be constant on the prime block. The multiplicities of $D$ are $n(0)=4$, four axis differences with multiplicity $1$, and four diagonals with multiplicity $2$. Thus
\[
Z^{\rm str}_{2p}=4^p+4+4\,2^p,\qquad
Z_{2p}(3)=4^p+2+2\,2^p+2\,3^p.
\]
At $2^bp^a$ raise these to the $2^{b-1}p^{a-1}$th power. At other rational ratios the structural count applies.

\paragraph{PCRs at every even order.}
Every word of proper period $d\mid k$ has componentwise zero embedding, because the geometric sum across repeats vanishes. Burnside therefore gives, for either structural or fixed-ratio total zero-word count $Z_k$,
\[
\#\{\text{zero PCRs}\}=\frac1k\left(Z_k+\sum_{d\mid k,\ d<k}\varphi(k/d)q^d\right).
\]
The single-odd-prime formula in \Cref{thm:twice-prime-embedding} does not apply at $k=30$; the rectangular formula is its distinct two-prime replacement.

\subsection{Twice-prime rational seed equalities}\label{ext:sec:seed}
Throughout this and the next section, $k=2p$ with odd prime $p$, and $h=(p-1)/2$. The $h+1$ numbers $1,\cos(\pi/p),\ldots,\cos(h\pi/p)$ have precisely the relation
\[
1+2\sum_{j=1}^{h}(-1)^j\cos(j\pi/p)=0.                         \tag{R}
\]
Indeed $2\cos(\pi/p)$ has degree $h$; its powers through degree $h-1$ are a basis, and the cosine polynomials are triangular by degree. Relation (R) follows by pairing terms of $\Phi_{2p}(\zeta_{2p})=0$.

\begin{theorem}[Rational raw seed classification]\label{ext:thm:seed}
The accidental ratios for the raw seed-imaginary form are exactly $\{3\}$. For the raw seed-real form they are exactly
\[
\{5/3,2,3,5,7\}.
\]
The latter statement concerns raw real equalities, not only negative-ray branch transitions.
\end{theorem}
\begin{proof}
The imaginary form has the same independent prime-sine blocks as the preceding lower-lambda formula, and the two real-axis positions are free. Thus the preceding rational lower classification applies.
For the real form, pair the two positions on each cosine and on its negative. With a harmless alternating swap, their coefficient differences $C_j$ are sums of four signed units. Let $d$ be the appropriately signed difference of the letters at exponents $0,p$. Relation (R) makes scalar vanishing equivalent to $\pi(C_j)=2\pi(d)$ for all $j$. Each vector defect $C_j-2d$ has even norm at most $8$. A nonzero scalar-killed such vector forces exactly the five ratios of Theorem~\ref{ext:thm:farey} with $t=2$. Conversely the following choices have $C-2d\ne0$ and $\pi_\rho(C-2d)=0$:
\[
\begin{array}{c|cc}
\rho&d&C\\\hline
5/3&(0,2)&(3,-1)\\
2&(0,2)&(2,0)\\
3&(0,0)&(1,-3)\\
5&(0,2)&(1,-1)\\
7&(0,2)&(1,-3)
\end{array}
\]
Every $d$ is a two-letter difference and every $C$ a four-letter signed sum; these choices can be repeated in all $h$ independent blocks. This gives actual words at every odd prime $p$.
\end{proof}
For reference the exact structural real-form count is
\[
Z_{\Re}^{\rm str}=4\,36^h+8\,6^h+4.
\]
The total real-form counts at the five resonances, in increasing order, are
\[
\begin{array}{c|l}
5/3&4\,36^h+4\,10^h+4\,6^h+2\,5^h+2\\
2&4\,36^h+4\,22^h+4\,6^h+2\,17^h+2\\
3&4\,44^h+6\,31^h+4\,10^h+2\\
5&4\,36^h+4\,10^h+4\,6^h+2\,25^h+2\\
7&4\,36^h+8\,6^h+2\,5^h+2.
\end{array}
\]
A finite-sum proof, avoiding reliance on these expansions, is as follows. Let $N_2(d)$ count ordered letter differences and $N_4(c)$ ordered four-letter signed sums. Then
\[
Z_{\Re}=\sum_dN_2(d)N_4(2d)^h.
\]
Use vector multiplicities for the structural count and scalar multiplicities for a fixed rational ratio. Direct evaluation of the two finite alphabets gives the displayed expansions. Independent positional remainder enumeration checked them at $k=6,10$.
The imaginary structural count is $16\,36^h$, and its total at $3$ is $16\,44^h$; lower counts are four times smaller.

\subsection{Complete rational midpoint classification at \texorpdfstring{$2p$}{2p}}\label{ext:sec:mid}
For each $j=1,\ldots,h$, let $A_j$ and $B_j$ be the sums of the two letters at the symmetric positions belonging to $\cos(j\pi/p)$ and $-\cos(j\pi/p)$. Swap the two pairs for odd $j$, and put
\[
C_j=A_j-B_j,\qquad D_j=A_j+B_j.
\]
Let $s\in V$ be the central letter at exponent $p$. Relation (R) gives an exact scalar criterion:
\[
\pi(C_j)=c\ \text{independent of }j,
\qquad c+2\sum_{j=1}^h\pi(D_j)+4\pi(s)=0.                \tag{M}
\]

Up to signed coordinate permutations, the possible common vector $C$ and its $D$ values are the following. Multiplicities count ordered four-letter assignments.
\begin{center}\small\begin{tabular}{c p{9.9cm}}\toprule
$C$ & $D$ values and multiplicities\\\midrule
$(0,0)$ & $(0,0)$:16; $(\pm4,0),(0,\pm4)$:1; $(\pm2,\pm2)$:4.\\
$(2,0)$ & $(\pm2,0),(0,\pm2)$:4.\\
$(1,1)$ & $(1,1),(-1,-1)$:8; $(3,-1),(-1,3),(1,-3),(-3,1)$:2.\\
$(4,0)$ & $(0,0)$:1.\\
$(3,1)$ & $(1,-1),(-1,1)$:2.\\
$(2,2)$ & $(0,0)$:4; $(2,-2),(-2,2)$:1.\\\bottomrule
\end{tabular}\end{center}
This table follows simply by writing $A=(C+D)/2$ and $B=(D-C)/2$ and counting the two signed-unit sums. It is a small exact algebraic identity, not a large-order computational premise.

Define $\Rat(x,y)=\max(|x|,|y|)/\min(|x|,|y|)$ when $xy\ne0$ and $|x|\ne|y|$, and omit it otherwise. For $h=(p-1)/2$, define five finite sets:
\begin{align*}
\mathcal R_0={}&\{\Rat(a,b): |a|+|b|\le p,\ |a|+|b|\text{ odd}\},\\
\mathcal R_{20}={}&\{\Rat(1+2a,2b): |a|+|b|\le h+1,\ a+b\equiv h+1\pmod2\},\\
\mathcal R_{11}={}&\{\Rat(1+2u+4v+4\epsilon,1+2u-4v):\\
 &\hspace{18mm} u=-h,-h+2,\ldots,h,\ -h\le v\le h,\ \epsilon=\pm1\},\\
\mathcal R_{31}={}&\{\Rat(7+2t,1-2t),\Rat(3+2t,5-2t):t=-h,-h+2,\ldots,h\},\\
\mathcal R_{22}={}&\{\Rat(3+2t,1-2t):-h\le t\le h\}.
\end{align*}
All parameters are integers; signs and interchange of coordinates are absorbed by $\Rat$.

\begin{theorem}[Midpoint spectrum and active realization]\label{ext:thm:mid}
The complete set of rational accidental midpoint ratios at $k=2p$ is
\[
\mathcal R_p=\mathcal R_0\cup\mathcal R_{20}\cup\mathcal R_{11}\cup\mathcal R_{31}\cup\mathcal R_{22}.
\]
Every ratio in this set is also realized with $\lambda_s(u)>0$. The largest ratio is
\[
\max\mathcal R_p=2p+4-(-1)^{(p-1)/2}.
\]
There are exactly four structural midpoint words, and all four have $\lambda=0$.
\end{theorem}
\begin{proof}
First assume $\rho\notin\E_2$. Equality of the scalar values of two $C_j$ forces equality of their vectors: a nonzero difference is an even-norm vector of norm at most $8$, whose possible rational annihilators are exactly $\E_2$. Thus all $C_j=C$.
For $C=0$, the vector $\sum D_j/2+s$ is any sum of $2h+1=p$ signed units, giving $\mathcal R_0$. For $C=(2,0)$, divide the defect in (M) by $2$; it becomes $(1+2a,2b)$ where $(a,b)$ is a sum of $h+1$ units, giving $\mathcal R_{20}$. For $C=(1,1)$, write
\[
\sum D_j=u(1,1)+2v(1,-1),\quad u=-h,-h+2,\ldots,h,\quad -h\le v\le h.
\]
The choices of $u,v$ are independent by the table. Taking the central letter to be $\epsilon e_1$, and using interchange symmetry for $\epsilon e_2$, gives $\mathcal R_{11}$. For $C=(3,1)$, the sum of the $D$ values is $t(1,-1)$, with $t\equiv h\pmod2$ and $|t|\le h$. Two central signs give ratio $1$ and are excluded; the other two give $\mathcal R_{31}$. For $C=(2,2)$, the sum is $2t(1,-1)$ for any integer $|t|\le h$, giving $\mathcal R_{22}$. The type $(4,0)$ gives either a structural zero or no ratio greater than one. Every listed choice is reversible into its constituent ordered letter pairs, proving sufficiency on actual words.

The excluded exceptional set $\E_2$ adds nothing. Ratio $2$ is in $\mathcal R_{20}$: use $(a,b)=(0,1)$ for even $h$, and $(-1,1)$ for odd $h$. Ratios $3,5$ are in $\mathcal R_{22}$ using $t=0,1$. Ratios $5/3,7$ are in $\mathcal R_{31}$ using $t=0$ for even $h$ and $t=-1$ for odd $h$. Thus every possible exceptional ratio is already in the proposed union.

For structural vanishing, the vector analogue of (M) holds with common $C$. Since each coordinate of $C-D_j$ is even, $C+2\sum D_j+4s\equiv pC\pmod4$. Hence each coordinate of $C$ is divisible by four. The type $C=0$ cannot work: it would make an odd number $p$ of signed units sum to zero. Only $C=\pm4e_i$ remain, with all $D_j=0$ and $s=\mp e_i$. They yield exactly four words and each symmetric pair has identical letters, so its lambda contribution is zero.

To make a nonstructural midpoint equality active, it suffices that some symmetric pair has distinct letters. Swapping those two positions leaves $C,D$, and hence midpoint zero, unchanged; it changes lambda by a nonzero real multiple of their weight difference. At least one of the two words has nonzero lambda; reversal changes its sign while preserving midpoint, yielding positive lambda. Types $20,11,31$ have such a pair in every realization. The set $\mathcal R_0$ is contained in $\mathcal R_{20}$: orient the odd coordinate as $1+2a$, and use its two possible signs to obtain the required parity with $|a|+|b|\le h+1$. For type $22$, if $|t|<h$, use at least one $D=0$ block, whose pairs are distinct. At $t=\pm h$, its ratio is already in $\mathcal R_{11}$ with $u=\mp h,v=0,\epsilon=-1$. Thus all ratios have active witnesses.

Finally, $\mathcal R_{11}$ supplies the maximum. Both coordinates are congruent to $1+2h$ modulo four, and $x+y=2+4u+4\epsilon$. If the smaller absolute coordinate is at least $3$, the ratio is at most $1+(4h+6)/3$. If it is $1$, that coordinate must be $+1$ for even $h$ and $-1$ for odd $h$. The other coordinate is then bounded in absolute value by $4h+5$ or $4h+7$, respectively. These extrema are attained at $u=h$, $\epsilon=1$, and respectively $v=h/2$ or $(h+1)/2$. The other four families have bounds at most $p+6\le2p+3$ (or the smaller $p-1,p+1,p+2$ bounds). This proves the stated maximum.
\end{proof}

\paragraph{An exact counting transfer.}
For reduced $\rho=a/b$, use integer scalar letters $S=\{\pm a,\pm b\}$. Put
\[
T_c(z)=\sum_{\substack{x_1,x_2,y_1,y_2\in S\\x_1+x_2-y_1-y_2=c}}
 z^{2(x_1+x_2+y_1+y_2)}.
\]
Then the total midpoint count is exactly
\[
Z_r(p,\rho)=\sum_c\sum_{s\in S}[z^{-c-4s}]T_c(z)^h.                 \tag{T}
\]
For the joint midpoint/lambda-zero count, restrict each summand to
$x_1-x_2+y_1-y_2=0$. Prime-sine independence makes this restriction necessary and sufficient blockwise for rational weights. Reversal pairs the nonzero lambda values, so the active midpoint count is half the difference between the total and joint counts. RC pairs active midpoint ties and selects exactly half of them in the lexicographic ideal.

At $p=3$, the spectrum is
\[
7/5,\ 3/2,\ 5/3,\ 2,\ 7/3,\ 3,\ 4,\ 5,\ 7,\ 9,\ 11,
\]
matching the complete $k=6$ critical list. The numbers of midpoint ratios at $p=5,7,11,13,17,19$ are $20,30,62,77,125,147$. These numbers are finite evaluations of the proven parametrization, not an asserted closed cardinality formula.

\begin{remark}[Do not remove structural midpoint ties at general order]
At $k=8$, the lower word $TTTAATA$ has componentwise midpoint zero but $\lambda_s=2\sqrt2\rho>0$. Therefore the twice-prime structural-tie inactivity statement must not be extended to all even orders. The general two-family theorem retains these ties.
\end{remark}

\subsection{Every real cyclotomic ratio is eventually realizable}\label{ext:sec:algebraic}
\begin{theorem}[Eventual positional realization]\label{ext:thm:algebraic}
A real algebraic number $\rho>1$ is realized as an accidental DNA embedding ratio at some even order if and only if it belongs to a cyclotomic field. For every representation $\rho=U(\zeta_n)/d$, with even $n\ge4$, $d\in\Z_{>0}$ and $U\in\Z[X]$ reduced to degree less than $n$, there is an explicit one-hot construction at
\[
k=n\ell_1\cdots\ell_t,
\]
where the $\ell_i$ are fresh distinct odd primes and $2^t\ge\max_e\norm{(2d\,\mathbf1_{e=0},-2U_e)}$.
\end{theorem}
\begin{proof}
Necessity is the preceding field gate. For sufficiency take $t\ge1$ satisfying the bound. For each $e=0,\ldots,n-1$, the vector $c_e=(2d\mathbf1_{e=0},-2U_e)$ has even norm at most $2^t$, so express it as a sum of exactly $2^t$ signed units, padding with opposite pairs. Place these units, with alternating signs, at the corners of a binary $t$-cube. Extend to the full $\ell_1\times\cdots\times\ell_t$ grid by collapsing all nonanchor values to one corner index, exactly as in Lemma~\ref{ext:lem:realization}, but using individual letters rather than letter pairs. The prime-root sum in each new coordinate reduces this array to a nonzero factor $\Gamma$ times $c_e$. CRT identifies all $(e,j_1,\ldots,j_t)$ with distinct positions in the length-$k$ word; every position receives one letter. The resulting component embeddings are
\[
H=2d\Gamma\ne0,\qquad L=-2\Gamma U(\zeta_n),
\]
so $\rho H+L=0$ and the zero is accidental. Explicitly one may take the exponent $\frac{k}{n}e+\sum_i\frac{k}{\ell_i}j_i\pmod k$; all coefficients of this CRT map are units in their own factors. No abstract coefficient is left without a positional realization.
\end{proof}
The cyclotomic-field gate is therefore sufficient \emph{after allowing the order to grow}, although it remains insufficient at a fixed order. Examples verified by exact polynomial division are $\rho=\sqrt2$, base $n=8$, fresh prime $3$, giving $k=24$; and $\rho=(7+3\sqrt5)/2$, base $n=10$, fresh primes $3,7,11$, giving $k=2310$. These are explicit upper bounds, not minimum realizing orders.

\begin{corollary}[Eventual raw realization for the other roles]
Over all even orders, the same necessary and sufficient cyclotomic-field condition holds for the raw real, imaginary, lower-lambda and midpoint equality families.
\end{corollary}
\begin{proof}
For the real and imaginary roles, rotate an embedding witness until the relevant component of its nonzero $H$ is nonzero. Such rotations exist because $k\ge4$. Delete the exponent-zero letter for a lower-lambda witness; its imaginary contribution was zero. For midpoint, interleave the embedding witness with its letterwise complement at order $2k$. This gives component weight sum zero and new component embedding $(1-\zeta_{2k})H\ne0$, while its scalar embedding is zero. Rotate to make its real high component nonzero and delete the exponent-zero letter; the midpoint form does not see that position. Necessity follows by solving the corresponding nonstructural linear relation in the real cyclotomic coefficient field, after the usual positive sine normalization for lambda.
\end{proof}
The midpoint witnesses in this corollary have scalar lambda zero. It does \emph{not} establish eventual active midpoint realization for every algebraic ratio. Fixed-order realization, efficient/minimal conductors, and active branch classification remain separate problems.

\paragraph{Uniform radical designs.}
The preceding uniform magnitude family is linearly independent over every cyclotomic coefficient field. Since all catalogue forms, not just embedding and normalized lambda, have coefficients in such fields, the same componentwise argument makes every zero in the entire catalogue structural. This does not remove structurally active midpoint ties such as the $k=8$ example.

\subsection{Residual geometry as a three-block problem}\label{ext:sec:paths}
The imported construction proves strict increase of the midpoint potential along arcs between positive-lambda states \cite{Babanskyy2026Parity}. The following block interface and max-plus formula are deductions, not a new claim to that monotonicity lemma.
Set
\[
\begin{gathered}
N=\{u:\lambda_s(u)\le0\},\\
P_0=\{u:\lambda_s(u)>0,a_s(u)=0\},\qquad
P_1=\{u:\lambda_s(u)>0,a_s(u)=1\}.
\end{gathered}
\]

\begin{theorem}[Three-block residual interface]\label{ext:thm:paths}
There is no original lower-graph arc from $P_0$ to $P_1$. Every residual arc respects the order
\[
P_0\longrightarrow N\longrightarrow P_1.
\]
The positive blocks contain all their original internal arcs. The core is the original graph induced on $N$ with only the zero-PCR seed arcs deleted. RC swaps the two positive blocks, reverses residual arcs and preserves the core.
Let $L_P$ be either positive-block longest path, $L_N$ the core longest path, and let $d_P(u)$ be the longest $P_0$-internal path ending at $u$. Define
\[
\eta(n)=\max\bigl(\{0\}\cup\{d_P(u)+1:u\in P_0,\ u\to n\}\bigr).
\]
Then the exact residual longest path is
\[
\boxed{L(D_s)=\max\left\{L_P,\
\max_{n_0\to\cdots\to n_j\text{ in }N}
[\eta(n_0)+j+\eta(\RC(n_j))]\right\}.}                         \tag{P}
\]
In particular $L_N\le L(D_s)\le2L_P+L_N+2$.
\end{theorem}
\begin{proof}
For any lower arc $u\to v$,
\[
r_s(v)-r_s(u)=\tan(\pi/k)(\lambda_s(u)+\lambda_s(v)).
\]
This follows by writing $P=x+iy$ in $(\zeta_k^{-1}-1)P$. If both lambdas are positive, the increment is strictly positive. A $P_0$ state has $r\ge0$, and a $P_1$ state has $r\le0$, so $P_0\to P_1$ is impossible. The two-family formula now checks all block types: $N\to P_0$, $P_1\to N$ and $P_1\to P_0$ have terminal indicator one; $P_0\to N$ and $N\to P_1$ have indicator zero. On each positive block it is zero, and on $N$ it is the zero-PCR seed indicator. The imported RC invariance gives the stated anti-isomorphism.
A residual path either lies inside a positive block or decomposes into a $P_0$ prefix, one core path, and a $P_1$ suffix; either end may be empty. For a fixed core path the longest possible prefix is $\eta(n_0)$. The RC image of a longest incoming prefix at $\RC(n_j)$ is a longest outgoing suffix at $n_j$, with length $\eta(\RC(n_j))$. These paths lie in disjoint blocks, so they concatenate without collision. Maximizing proves (P). The inequalities follow from $\eta\le L_P+1$.
\end{proof}
Formula (P) can be evaluated by a weighted DAG dynamic program on the core after computing the two boundary functions; it does not claim subexponential enumeration of all lower states.

\begin{center}\begin{tabular}{llrrr}\toprule
$k$ & Weight or interval & $L_P$ & $L_N$ & $L(D_s)$\\\midrule
4 & any atlas cell &2&11&17\\
6 & first atlas interval &9&43&63\\
6 & $\rho=3$ &8&47&65\\
6 & $3<\rho<4$ &9&39&59\\
6 & $4<\rho<5$ &8&39&57\\
8 & $\rho=2$ &33&79&147\\
8 & $\rho=(7+3\sqrt5)/2$ &28&85&143\\
8 & $\rho=\sqrt{13}$ &27&85&141\\
8 & $\rho=\sqrt[3]{2}$ &33&93&161\\\bottomrule
\end{tabular}\end{center}
All 199 certified strata at $k=4,6,8$ satisfy equality in the upper bound, but we assert only the exact formula (P) and the inequality at arbitrary order. An all-order equality claim would need an additional argument aligning extremal prefixes, core paths, and suffixes.

\subsection{Minimal root locations, positivity, and finite optimization}\label{ext:sec:remaining}
\begin{proposition}[Minimal one-parameter cut set]
Let a complete finite affine decision catalogue on an open interval be given, and evaluate the deterministic output on every point and interval cell. A root is indispensable to a point/interval partition exactly when the outputs on its left interval, at the point, and on its right interval are not all equal. Keeping exactly these roots gives the unique minimum set of root locations for such a partition. With $E$ indispensable roots it has $2E+1$ cells; the number of distinct outputs can be smaller.
\end{proposition}
\begin{proof}
If the three outputs agree, removing that root merges cells with identical output. Conversely, without an indispensable root the output would have to be constant in a neighborhood containing all three local cells, a contradiction. Finite repeated deletion cannot change this local necessity. The count is $E$ points and $E+1$ open intervals. A point-only anomaly must therefore be retained even when its adjacent outputs agree.
\end{proof}
Applied to the complete small atlases: $k=4$ has one indispensable root, three cells and two distinct terminals; $k=6$ has eleven indispensable roots, twenty-three cells and seventeen terminals. This is not a general solution for minimum forms in higher-dimensional weight space. The complete $k=8$ atlas is given in \Cref{thm:complete-atlas}.

\begin{proposition}[Two barriers to terminal Galois transport]
A field automorphism of a real number field preserving positivity of every element is the identity. A fixed coordinate permutation on words over an alphabet with at least two letters preserves all directed de Bruijn arcs only when it is the identity; it reverses all arcs only when it is position reversal.
\end{proposition}
\begin{proof}
If $x\ne\sigma(x)$, a rational strictly between them supplies an element whose sign changes under $\sigma$. For the graph statement, write the image of a word as $(w_{\pi(0)},\ldots,w_{\pi(k-1)})$. In an arc $w\to(w_1,\ldots,w_{k-1},a)$, the free appended letter cannot enter an overlap constraint. Those constraints then force $\pi(j+1)=\pi(j)+1$ for all $j$, hence the identity. Compose an arc-reversing permutation with position reversal to obtain the first case.
\end{proof}
These barriers do not exclude a finite set of certificates retaining positivity, accidental terminal coincidences, or alphabet symmetries. They explain why equality-level Galois covariance alone cannot be promoted to a terminal orbit classification.

\paragraph{An explicit, bounded optimization result.}
Choose the projective angular coordinate $\theta=\arctan\rho\in(\pi/4,\pi/2)$, and define robustness as distance to all critical ratios and the two domain boundaries in this coordinate. First minimize residual longest path in the complete atlas, then maximize robustness inside an optimal open cell. At $k=4$, the widest optimal cell is $(1,3)$; its angular midpoint is
\[
\rho=(1+\sqrt5)/2.
\]
At $k=6$, the minimum is $L(D)=57$ for $\rho\ge4$. Among the optimal open cells, $(11,\infty)$ is angularly widest, giving
\[
\rho=11+\sqrt{122}.
\]
For example its width is $\arctan(1/11)$; the other finite optimal-cell widths are $\arctan(1/21)$, $\arctan(1/18)$, $\arctan(1/32)$, and $\arctan(1/50)$, all smaller. This is an exact answer for a declared metric and two complete small atlases, not a universal or biologically optimal weight. The first ratio is the ordinary golden ratio, not the earlier landmark $\varphi^4$.

\section{Technical supplement: the earlier length-131 escape}

\subsection{An earlier length-131 escape construction}
\label{sec:construction-131}
This retained construction documents one explicit route out of the weighted
components. Its upper bound is superseded by \Cref{thm:construction-107}.

For a lower word $u$ and a nonempty proper letter set $B$, consider
the simultaneous cochain change
\[
 \Delta_{u,B}=\sum_{a\in B}(\ind_{ua}-\ind_{au})
       +J\!\left(\sum_{a\in B}(\ind_{ua}-\ind_{au})\right).
\]
It preserves RC and the sum on every PCR. It does not by itself
guarantee Boolean indicators or acyclicity; both must be verified.

\begin{proposition}[Four changes of component]\label{prop:construction-131}
Start with the weighted terminal $M_0$ for $\rho=49/16$
(row \texttt{k8\_c094}). Apply the four changes in
\Cref{tab:patches} in order. All five endpoints are RC MDS
of size 8230, with
\[
 \boxed{L(M_0),\ldots,L(M_4)=141,135,135,133,131.}
\]
They occupy five distinct ordinary components and each attains
the optimum in its own component. The last component is distinct
from all 21 in \Cref{tab:component-optima}.
\end{proposition}
\begin{proof}[Exact certificates]
Direct reconstruction checks all $4^8$ membership bits after each
patch, and checks RC, one word per PCR and acyclicity. Integer
ranks and explicit longest paths give the upper and attained
bounds. One-hit simple cycles of lengths $142,136,136,134,132$
give the matching component lower bounds. Ten cycle separators
distinguish all pairs of endpoints; another 21 distinguish the
last endpoint from the weighted components. Each separator has
at most 15 arcs. The separate checker tests these claims without
importing the discovery search.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{clcrr}
\toprule
Step & $u$ & $B$ & Changed words & $L$ after\\
\midrule
1&\texttt{ATCGGCG}&$\{T\}$&4&135\\
2&\texttt{ATTACTG}&$\{G,T\}$&8&135\\
3&\texttt{CCGCCCG}&$\{C\}$&4&133\\
4&\texttt{GTTCTTG}&$\{T\}$&4&131\\
\bottomrule
\end{tabular}
\caption{Explicit simultaneous changes; the neutral second step
changes component. Its necessity or minimal number of moves is not claimed.}
\label{tab:patches}
\end{table}

The four changed supports are disjoint. A compact final membership
rule is
\[
 \ind_{M_4}(w)=m_{49/16}(w)-\ind_D(w)+\ind_A(w),
\]
where the following columns list $D$ and $A$; rows are not canonical
pairings.
\begin{center}
\begin{tabular}{ll}
\toprule
Remove ($D$)&Add ($A$)\\\midrule
\texttt{CAAGAACA}&\texttt{ACAAGAAC}\\
\texttt{CAGTAATA}&\texttt{ACAGTAAT}\\
\texttt{CAGTAATC}&\texttt{ACGCCGAT}\\
\texttt{CCCGCCCG}&\texttt{ATCGGCGT}\\
\texttt{CGCCGATA}&\texttt{ATTACTGG}\\
\texttt{CGGGCGGG}&\texttt{ATTACTGT}\\
\texttt{GATTACTG}&\texttt{CCAGTAAT}\\
\texttt{TATCGGCG}&\texttt{CCGCCCGC}\\
\texttt{TATTACTG}&\texttt{GCGGGCGG}\\
\texttt{TGTTCTTG}&\texttt{GTTCTTGT}\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}[Global upper bound, exact component optimum]
\label{cor:global-upper-131}
For RC DNA MDS at $k=8$,
\[
 \min_{M\ {\rm RC\ MDS}}L(M)\le131,\qquad
 \min_{N\in\CF(M_4)}L(N)=131.
\]
The final upper residual has length 130 in edges. Its longest
avoiding word has 138 letters, so every DNA word of length 139
contains a selected eight-letter window.
\end{corollary}

The final one-hit cycle is the cyclic concatenation of these lines:
\begin{center}\ttfamily\small
CGCGGAGGAGCCGACCCCACCACACAACAAAAAAACAACACAAGAAGACC\\
AGCAGCCGAGGAGGATAGGCCTATCCTCCTCGGCTGCTGGTCTTCTTGTG\\
TTGTTTTTTTGTTCTTGGGTGCTGGGCTGATG
\end{center}
Its length is 132, its seven-letter prefixes are distinct, and its
only selected cyclic eight-letter window is \texttt{GCGCGGAG}
at zero-based index 131. Deleting that arc leaves 131 residual
arcs. The machine-readable string in
\pathfile{cycle_132_compact.json} is checked against the cycle
certificate. Any improvement to $L\le130$ must hit this cycle at
least twice, and therefore leave this component.

\subsubsection{Reproducibility and evidence boundary}
The public package contains the original 30-row regression capsule,
the complete 199-row atlas, mixed-wall and component certificates,
and the retiming construction. The atlas checks 11,432,704 word
decisions. The retiming checker verifies 72 certificate occurrences
(not 72 distinct sets), 42 retimings, 30 lower-bound cycles and
31 short separators. Its 24 semantic mutations include missing
lower bounds and a duplicated parity sector. The atlas and wall
checkers have 18 and 15 further mutation controls respectively.
Small exhaustive tests cover $(q,k)=(2,2),(2,4),(4,2)$ and 64
RC-feasibility queries, plus 260 bounded autodual ranks.

All finite outputs have a declared scope. A rank certificate proves
a universal path bound for its finite DAG; a completed list proves
a complete atlas only because the affine-root reduction is
exhaustive. None of these checks proves an all-order theorem by
sampling. Distinct implementations remain AI-assisted checks,
not independent human acceptance. No timeout or incomplete
search is used to claim that a shorter global construction is
impossible.

\section{Technical supplement: local exclusion domains}

\subsection{What the finite exclusions do and do not prove}
\label{sec:scoped-exclusions}
A PCR group below is either a stable PCR or a pair of nonstable
PCRs interchanged by RC. A chart site is a lower-vertex pair
$\{u,\theta u\}$ in \Cref{thm:bounded-chart}; it is not a PCR
group or a legal move. Changing these definitions changes a
neighbourhood and can invalidate a purported exclusion.

\begin{proposition}[Exact local exclusions]
\label{prop:local-exclusions}
The following finite statements hold for the exact packaged bases.
\begin{enumerate}
\item In the 99-PCR region generated by the displayed critical
cycle of $M_{121}$ and its RC image, with the exterior fixed,
the minimum RC MDS length is 121.
\item Changing at most four RC-PCR groups of $M_{111}$ cannot
produce an RC MDS of length at most 110.
\item Changing at most three RC-PCR groups of $M_{109}$ and
then applying arbitrary integral retiming cannot attain length
at most 108. The minimum in that family is 109. Retiming the
base before measuring the radius is not included.
\item In the chart based at the canonical $M_{107}$, allowing
at most three sites, arbitrary integral site coefficients, all
128 stable bits and an arbitrary integral gradient gives minimum
RC MDS length 107.
\item In each of eight specified regions around $S$ of
\Cref{prop:8232}, with respectively $1,13,139,64,128,256,512,1024$
nonstable groups free and all stable choices unrestricted, the
minimum cardinality at path bound 106 is 8232. These are eight
specified regions, not all regions of those sizes.
\end{enumerate}
\end{proposition}
\begin{proof}[Exact finite proof objects]
For the first statement the verifier reconstructs 51 RC-compatible
option domains with 382 initial options and checks 53 walk cuts,
202 option eliminations and a terminal contradiction. No numerical
solver status enters this implication chain.

For the four-group radius, 2486 path or cycle cuts support an
exhaustive branching certificate with 533,138 nodes. Each node
has its declared domain and cut bound recomputed, so complete
branch coverage supplies the exclusion. A two-group change
repairs the old critical cycles but creates a seven-cycle,
showing why PCR and critical-cycle conditions alone are insufficient.
For the three-group radius around $M_{109}$, the 1069 cuts are
all closed walks; their weights are unchanged by subsequent
retiming. The 45,845-node proof thus excludes the full retiming
closure of the stated radius. A separate acyclic three-group
change hits each of the 6,931,456 old critical cycles three
times but has component optimum 111. The exhaustive old-cycle
count uses a tight-clock DAG and is independently replayed.

For three chart sites, globally checked support conditions reduce
the $\binom{8192}{3}=91,592,417,280$ triples to 24,592 necessary
ones. Lifting a rational certificate to an omitted site requires
both vanishing of its combined coefficients and the divisibility
conditions used in row normalization. The verifier checks these
conditions before using a lifted support clause. It reconstructs
the complete support recursion, then checks every surviving triple
by rational Farkas combinations, integer strips, modular equalities
or rounded valid inequalities. There are no unresolved triples.
The 1323 closed walks and all rational coefficients are included;
the checker uses integer and rational arithmetic only.

For the eight regions, deleting all 988 stable-PCR arcs is a valid
relaxation. The verifier checks 844 sequential eliminations of
nonstable options using residual cycles or 107-arc paths. An
option is removed only using already proved residual arcs or
fixed exterior arcs. Every region ends with an empty domain if
all its nonstable PCRs are singly hit. Cost at most 8231 has
this property; the base $S$ attains 8232 in each region.
\end{proof}

The finite cut relaxation for the four-group radius has exact
fractional minimum $1/2$, certified by a feasible rational point
and matching dual multipliers. The corresponding integer cut
system requires at least five changed groups, hence its gap is
at least ten. This concerns that particular relaxation. Adding
more valid inequalities or changing the objective changes the
statement; it is not a universal integrality-gap theorem for
the global problem.

\subsubsection{A boundary clause needs its assumptions}
Each regional elimination proof supplies a set $B$ of exterior
RC literals and a set $\mathcal T$ of nonstable PCR representatives
whose one-selection property the proof used. Writing
$c_P=|M\cap P|$, its valid extension to any RC feedback set at
the target length is
\begin{equation}
 \sum_{b\in B}\ind_M(b)+\sum_{P\in\mathcal T}(c_P-1)\ge1.
 \label{eq:regional-surplus}
\end{equation}
Indeed, if the nonnegative integral left side were zero, all
boundary arcs would remain residual and all used PCRs would
be singly hit, so the identical inductive contradiction would
apply. At cost at most 8231 the nonstable surplus vanishes,
and the bare boundary clause is valid. At higher cost it need
not vanish. This surplus is different from the stable-PCR
surplus in \Cref{cor:surplus-two-arm}.

The shortest supplied boundary clause has 21 RC literals and
uses 12 group assumptions and eight cycles. Both $S_A,S_B$
satisfy all eight bare clauses while moving the double-PCR
surplus to a different nonstable group. Thus these clauses
are useful necessary constraints, not global refutations.
The companion also checks 214 globally valid closed-walk cuts
at length 106, of which 187 require one hit and 27 require two.
Their validity does not imply their sufficiency.

\subsubsection{Reproducibility and scope}
The companion retains the literal inputs and exact proof objects for these
local exclusions. Its separate base-four checks recompute the positive
endpoints and sharp parity example; small-instance tests exercise the
conditional stable-completion and lifted two-arm implementations. Such
checks support implementations; the uniform results depend on their proofs.
Each exclusion is tied to the stated base, exterior, neighbourhood or affine
family. None certifies the missing global optimum.

\section{Technical supplement: wall proofs, regressions, and finite evidence}

\subsection{An exact bounded DNA chamber atlas}
\label{sec:finite-atlas}

We retain the original thirty-row regression result alongside the complete
order-eight classification in \Cref{thm:complete-atlas}. It uses the DNA family
\eqref{eq:dna-weights}, the complete catalog of \Cref{def:decision-catalog},
exact algebraic sign evaluation, and the deterministic selector of
\Cref{thm:imported-selector}.  The range is exactly thirty rows: every
interval and critical point for $k=4,6$, and four named weights for $k=8$.

The landmarks are
\[
  \begin{array}{c|c}
  \role{rat2} & 2\\
  \role{gold5} & (7+3\sqrt5)/2\\
  \role{quad13} & \sqrt{13}\\
  \role{cubic2} & \sqrt[3]{2}.
  \end{array}
\]

\begin{proposition}[Exact small DNA chamber atlas]
\label{prop:finite-atlas}
Under the conventions above:
\begin{enumerate}
  \item The complete $k=4$ diagram has three cells and two terminal/residual
        classes.  Its sole critical ratio is $\rho=3$; the class for
        $1<\rho\le3$ differs in sixteen selected words from the class for
        $\rho>3$.  Both have longest residual path $17$.
  \item The complete $k=6$ diagram has the eleven ordered critical ratios
  \[
    \frac75,\frac32,\frac53,2,\frac73,3,4,5,7,9,11,
  \]
  hence twenty-three point/interval cells and seventeen terminal/residual
  classes.  Its longest-path phase is
  \[
    \begin{array}{c|c}
    1<\rho\le7/3 & 63\\
    7/3<\rho\le3 & 65\\
    3<\rho<4 & 59\\
    \rho\ge4 & 57.
    \end{array}
  \]
  Except at $\rho=3$, every cell has $144$ lower zeros and $220$ physical
  firings; at $\rho=3$ the counts are $176$ and $212$.
  \item At $k=8$, the four declared landmarks give four distinct terminal
        sets, midpoint ideals, and residual digraphs, although all four have
        $256$ zero-embedding words, $70$ zero PCRs, $576$ lower-zero states,
        $3952$ firings, and minimum cardinality $8230$.  Their longest paths
        are respectively $147,143,141,161$ in the landmark order above.
  \item Every unequal pair in the frozen landmark comparisons differs outside
        zero-PCR tie representatives.  No equal complete covector produced
        two different terminal payloads.
\end{enumerate}
\end{proposition}

\begin{proof}[Computer-assisted proof]
All thirty cells were generated with exact arithmetic over rational and
represented real algebraic numbers.  For each row, the producer enumerated all labelled words,
constructed the seed and midpoint ideal, formed the direct terminal, and
checked literal reverse-complement invariance, one representative per PCR,
and acyclicity.  It then computed the labelled residual digraph and longest
path.

An independent checker reconstructed the complete decision covector,
terminal, legal firing replay, residual arcs, topological order, path
histogram, and all pairwise comparisons.  Two sequential producer runs and
normal/optimized checker runs had identical canonical scientific payloads.
The assurance layer rejected twenty-nine typed semantic mutations, including
reversed gradients, omitted decision forms, floating zero tests, changed tie
rules, incomplete cell sets, and altered path statistics.  The canonical
producer and validator payload hashes are recorded in
\Cref{app:finite-evidence}.
\end{proof}

This regression proposition alone does not prove the complete $k=8$
diagram; \Cref{thm:complete-atlas} supplies that extension.
The incompatibility of optimal weights is resolved in
\Cref{prop:family-optima}.  In fact the $k=6$ landmark ranking favors \role{gold5},
whereas among the four $k=8$ controls \role{quad13} is shorter.  Equal zero
counts can coexist with thousands of selected-word changes, showing why
zero-sector extremality and residual geometry are distinct objectives.

\subsection{Wall geometry and the complete DNA atlas}
\label{sec:walls-atlas}
Write $\theta=\RC$ on lower vertices, $J=\RC$ on arcs, and
$\alpha=2\pi/k$. We use the gradient convention \eqref{eq:gradient}.
The basic identity, also used in \Cref{ext:thm:paths}, is
\begin{equation}
 r_s(v)-r_s(u)=\tan(\pi/k)\bigl(\lambda_s(u)+\lambda_s(v)\bigr)
 \quad (u\to v).
 \label{eq:wall-increment}
\end{equation}

\subsubsection{Regular midpoint walls}
Consider an admissible affine weight path $s_t=s_0+t\dot s$. Call its
wall at zero \emph{regular} if every lambda form either vanishes
identically on this path or is nonzero at zero. Restrict to a sufficiently
small neighborhood with no other roots. Let
\[
 S=\{u:\lambda_{s_0}(u)>0,\ r_{s_0}(u)=0,\ \dot r(u)\ne0\}.
\]
Subscripts $-,0,+$ denote the two exact side germs and the point.

\begin{theorem}[Regular wall locality]\label{thm:regular-wall}
The set $S$ is RC-stable and no two of its vertices are adjacent.
The seed is constant and
\[
 m_+-m_-=\nabla f,\qquad
 f(u)=-\sgn\dot r(u)\ \ (u\in S),\quad f=0\ \text{otherwise}.
\]
Thus $|M_+\triangle M_-|=2q|S|$. Between any two of the three
germs the same formula holds using only the vertices whose midpoint
indicator changes. Their three lower residual lengths lie in an
interval of width at most two.
\end{theorem}
\begin{proof}
The two-family formula makes the seed constant. Only vertices of $S$
can change $a_s$, with the stated signs. Identity
\eqref{eq:wall-increment} rules out adjacent vertices of $S$; it also
rules out loops there. The incident stars are disjoint. On each star
both endpoint indicators are Boolean, so the change exchanges all
$q$ incoming and $q$ outgoing arcs. In each residual a changing
vertex is a source or a sink. A path meets these vertices only at
its endpoints. Deleting them leaves a path in the same induced
residual outside $S$; hence every length lies between the longest
path there and that length plus two. Finally
$\lambda(\theta u)=\lambda(u)$, $r(\theta u)=-r(u)$ and
$a(u)+a(\theta u)=1$ on $S$, including the frozen point tie.
This proves RC stability and all point comparisons.
\end{proof}
The bound two is attained at $k=8$, $\rho=4\sqrt2-1$, where the
lengths are $(145,143,143)$. It does not apply to a mixed wall.

\subsubsection{Singular vertices and mixed walls}
Put $Z=\{z:\lambda_{s_0}(z)=0\}$, including identically zero forms.
For a letter $c$ define
\[
 x_c(z)=\Re P_{s_0}(zc).
\]
If $y_c$ is the tail of $cz$ and $v_c$ the head of $zc$, rotation gives
\[
 \lambda(y_c)=x_c(z)\sin\alpha,\qquad
 \lambda(v_c)=-x_c(z)\sin\alpha.                     \tag{W1}
\]

\begin{lemma}[Singular subgraph]\label{lem:singular-subgraph}
The original graph induced on $Z$ is a disjoint union of isolated
vertices and zero-embedding PCR cycles. Each cycle has length dividing
$k$, and its midpoint potential is constant, equal to $-W_s(w)$.
A zero PCR with nonzero embedding derivative along the weight path
has period exactly $k$.
\end{lemma}
\begin{proof}
Since $x_c(z)$ is a fixed real number plus $s_0(c)$, injectivity
allows at most one letter with $x_c(z)=0$. Equation (W1) shows that
this letter gives both the unique incoming and the unique outgoing
internal arc. Thus internal indegree and outdegree are either both
zero or both one. Rotation of a zero embedding supplies the
successor, so the cycles are precisely the zero PCRs, without tails.
Their total letter weight is rotation invariant, proving the
potential formula. A word of proper period $d\mid k$ has embedding
zero for every weight, by the geometric sum across repeats; its
derivative cannot be nonzero.
\end{proof}

For any two germs $\sigma,\tau\in\{-,0,+\}$, put
$\Delta a=a_\tau-a_\sigma$ and
$\Delta h=\ind_{\lambda_\tau>0}-\ind_{\lambda_\sigma>0}$. For
$x_c(z)\ne0$ define
\[
 \gamma_c(z)=\Delta a(z)-\Delta h(z)\ind_{x_c(z)<0}.
\]
Let $e_\tau(C)$ be the unique arc of a singular PCR $C$ selected
by terminal $\tau$. Keep the definition of $S$ from the regular case.

\begin{theorem}[Disjoint mixed-wall formula]\label{thm:mixed-wall}
One has the exact cochain identity
\begin{align}
 m_\tau-m_\sigma={}&\nabla(\ind_S\Delta a)
 +\sum_{\substack{z\in Z,\ c\in\A\\x_c(z)\ne0}}
       \gamma_c(z)(\ind_{zc}-\ind_{cz}) \notag\\
 &+\sum_{C\subset G[Z]}(\ind_{e_\tau(C)}-\ind_{e_\sigma(C)}).
 \label{eq:mixed-wall}
\end{align}
All nonzero summands have disjoint supports, except for the
incoming/outgoing arcs already grouped into one star. In particular,
\[
 |M_\tau\triangle M_\sigma|=2q\,s_{\sigma\tau}
                       +2e_{\sigma\tau}+2c_{\sigma\tau},
\]
where $s$ counts changed midpoint vertices in $S$,
$e=\sum_{z,c}|\gamma_c(z)|$, and $c$ counts singular PCRs whose
selected representative changes.
\end{theorem}
\begin{proof}
Outside $Z$, only midpoint indicators at $S$ change. On $zc$ with
$x_c(z)\ne0$, the seed is $(1-h_\tau(z))h(v_c)$. After separating
a possible midpoint change at $v_c$, its difference is
$\Delta a(z)-\Delta h(z)h(v_c)=\gamma_c(z)$ by (W1).
The companion $cz$ has the negative difference. The inequalities
$0\le a_\tau\le h_\tau\le1$ give $\gamma_c(z)\in\{-1,0,1\}$.

For the boundary check, if $u\in S$ and $u\to z$ with $z\in Z$,
\eqref{eq:wall-increment} gives $r(z)>0$, so $a_\tau(z)=0$
in all germs and the singular contribution on that arc vanishes.
If $z\to u$, then $r(z)<0$, so $a_\tau(z)=h_\tau(z)$ and the
same conclusion holds. Thus nonzero singular contributions do not
overlap midpoint stars. Each external arc has only one endpoint
in $Z$; a companion coincidence is a homopolymer loop and has
$x_c(z)=0$, hence is excluded. Internal arcs belong to the disjoint
PCRs of \Cref{lem:singular-subgraph}, each with one selected arc.
All other arcs are unchanged. Summing absolute values proves the count.
\end{proof}
Freezing $a_\tau$ to $a_0$ on $S$ performs commuting complete
source/sink moves and gives an RC MDS within two length units of
each original germ. This does not bound the difference between
distinct singular germs. Nor does \eqref{eq:mixed-wall} assert
that its partial companion exchanges are individually legal moves:
Boolean membership and acyclicity must be checked on any proposed
intermediate state.

\subsection{Ancillary atlas properties and wall examples}
\begin{proposition}[Embedding spectrum in the quadratic slice]
\label{prop:quadratic-embedding}
At $k=8$ the accidental DNA embedding ratios are
\[
 \sqrt2,\quad 2\sqrt2-1,\quad1+\sqrt2,\quad
 1+2\sqrt2,\quad3+2\sqrt2.
\]
Their total zero-word counts are respectively $288,352,648,352,576$,
including 256 structural words. At $k=2^b$, $b\ge3$, restricted
to $\rho\in\Q(\sqrt2)$, the same list is complete and
\[
 Z_{2^b}(\rho)=Z_8(\rho)^{2^{b-3}}.
\]
\end{proposition}
\begin{proof}
Antipodal pairing reduces the embedding to four entries of $D$.
The exact enumeration of $9^4$ tuples, with ordered-letter
multiplicities, checks both real and imaginary coordinates and
agrees with all $4^8$ positional words. If a zero is accidental,
at least one nonstructural coordinate is nonzero as a form, so
its ratio lies in $\Q(\sqrt2)$; no additional real ratio is omitted.
For the lift, $\{1,\zeta_{2^b},\ldots,\zeta_{2^b}^{r-1}\}$ is a
basis over $\Q(\zeta_8)$, where $r=2^{b-3}$. Separating exponents
modulo $r$ gives $r$ independent eight-position words. Scalar
and componentwise vanishing hold exactly block by block, proving
the spectrum and count. Other subfields at higher order are not
classified by this argument.
\end{proof}

\begin{proposition}[Exact family optima and a failed Galois quotient]
\label{prop:family-optima}
For the fixed selector,
\[
 \min_{\rho>1}L_6(\rho)=57,\quad
 \operatorname*{argmin}L_6=[4,\infty),
\]
\[
 \min_{\rho>1}L_8(\rho)=141,\quad
 \operatorname*{argmin}L_8=[3,1+2\sqrt2).
\]
Consequently no fixed ratio minimizes this family at every even order.
Moreover, Galois conjugation does not define an operation on terminal
equivalence classes, even when all four ratios remain admissible.
\end{proposition}
\begin{proof}
Upper ranks and attaining paths give the exact length on each
stratum. The ten optimal $k=6$ strata and sixteen optimal $k=8$
strata join to the displayed intervals; the excluded right endpoint
at $k=8$ has length 155. Since $1+2\sqrt2<4$, these loci are disjoint.

For the last assertion let
$x=5-\sqrt2$ and $y=(17+6\sqrt2)/7$.
Exact evaluation gives the same terminal at $x$ and $y$, but
their conjugates under $\sqrt2\mapsto-\sqrt2$ have residual lengths
143 and 161 and hence different terminals. All ratios exceed one.
This disproves descent to terminal classes without contradicting
the typed equality-certificate covariance.
\end{proof}

The length bound in \Cref{ext:thm:paths} is attained on all 199 strata
at $k=4,6,8$; no all-order equality is inferred. The mixed-wall
formula is checked on all 33 comparisons at eleven walls.
For example at $k=8$, $\rho=3+2\sqrt2$, the side difference is
\[
2056=8\cdot112+2\cdot540+2\cdot40,
\]
while the lengths are $(143,163,143)$. After freezing regular
midpoint changes they are $(145,163,143)$, so a width-20 excursion
persists. At $(1+2\sqrt2)/3$ the embedding-zero count remains 256
but the component changes: new zero PCRs alone cannot detect all
component changes. At $(5+4\sqrt2)/7$ the three lengths are all
149 while the components are distinct. Equal length is therefore
not a complete component invariant.

\subsection{Technical normalization details}
\label{app:component-details}

The prime-sine independence argument is proved once in \Cref{lem:prime-sines}; that proof supplies the normalization used here.

\subsubsection{Decision traces and sufficient forms}
The five-role catalogue retains a transparent branch trace. Structural forms
are registered separately from nonzero hyperplanes. The two-family theorem
(\Cref{ext:thm:two}) proves that the lambda and midpoint signs suffice;
retaining all five roles is an audit choice, not a minimality claim.
A point stratum is retained separately from its adjacent intervals.

\subsubsection{Certificate height}
Raw positional polynomials have coefficients in $\{-1,0,1\}$, with one
signed one-hot letter per position. The role-transformed Laurent
polynomials $A,B$ need not have these coefficients. For example the
midpoint polynomial of $TTT$ at $k=4$ contains the constant coefficient
$-6$, since $A(z)=\sum_{e=1}^3(z^e+z^{-e}-2)$.
For a word of length $n$, all five role templates satisfy the safe bounds
\[
 \|A\|_1,\|B\|_1\le4n,\qquad
 \|UA+dB\|_1\le4n(\|U\|_1+d)\quad(d>0).
\]
A common Laurent shift preserves this bound. The cleared degree is
$O(k+\deg U)$. These polynomial height bounds suffice for the bit
complexity statement, without asserting that every bounded polynomial
has a positional realization.

\subsection{Finite evidence and reproducibility boundary}
\label{app:finite-evidence}

The original regression proposition uses a canonical thirty-row payload.  Its frozen
identities are
\begin{align*}
  \text{producer payload prefix: }&aca5d5fc81c839c218b6eefaaf00acdc\ldots,\\
  \text{validator payload prefix: }&b79051b4190d6f13b9bb183fe1299fb6\ldots.
\end{align*}
The full SHA-256 values, schemas, exact row table, independent reconstruction
code, and replay instructions are included in the public finite-assurance
capsule distributed with this article.

\Cref{thm:twice-prime-embedding} has a separate finite arithmetic checker with payload prefix
\texttt{9ed015120913ea30}.  It verifies selected composition identities, word
counts and the $k=12$ orbit count, and uses $k=30$ only as an out-of-domain
negative control.  It is not a premise of the all-order proof.

The finite range is:
\[
  3\text{ rows at }k=4,
  \qquad 23\text{ rows at }k=6,
  \qquad 4\text{ named landmarks at }k=8.
\]
No floating-point decision enters the scientific payload.  Every row checks
the direct formula against a legal firing replay, literal RC invariance,
one-per-PCR cardinality, and acyclicity by both Kahn elimination and an
independent depth-first search.  Longest paths are counted in edges; the
corresponding vertex length is one larger for a nonempty path.

This regression capsule is exact inside its declared range. The extended
capsules supply the complete $k=8$ atlas, component classification, retiming
certificates and the 131 construction, as described in
\Cref{sec:construction-131}. Neither capsule claims a terminal atlas at
$k\ge10$, biological performance or a deduction of uniform theorems
from finite rows.

\begingroup
\small
\bibliographystyle{plain}
\bibliography{refs}
\endgroup

\end{document}